\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage[sc]{mathpazo}
\usepackage[scaled=0.86]{helvet}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns,positioning}
\usepackage[most]{tcolorbox}
\usepackage[titles]{tocloft}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{accent}{HTML}{B5472F}
\definecolor{cool}{HTML}{2F6F8F}
\definecolor{pale}{HTML}{C9CED6}
\definecolor{wash}{HTML}{F5F3EE}
\hypersetup{pdftitle={A Space-Optimal Approximation Scheme for Matching in Random-Order Streams},pdfauthor={Yahel Uffenheimer},colorlinks=true,linkcolor=cool,citecolor=accent,urlcolor=cool}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{fact}[theorem]{Fact}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{fact}{Fact}{Facts}
\crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}

\newtcolorbox{algobox}[1]{enhanced,breakable,colback=wash,colframe=ink!55,boxrule=0.5pt,arc=2pt,
  left=9pt,right=9pt,top=6pt,bottom=6pt,fonttitle=\bfseries,coltitle=ink,colbacktitle=wash,
  titlerule=0.4pt,title={#1}}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathop{\mathbb{E}}}
\renewcommand{\Pr}{\mathop{\mathbb{P}}}
\newcommand{\Eone}{\mathbb{E}_1}
\newcommand{\Pone}{\mathbb{P}_1}
\newcommand{\Var}{\mathop{\mathrm{Var}}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cut}{\mathrm{cut}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\Trim}{{\normalfont\scshape Trim}}
\newcommand{\Select}{{\normalfont\scshape Select}}
\newcommand{\Ko}{K^{\circ}}
\newcommand{\Ho}{H^{\circ}}
\newcommand{\Jhat}{\widehat{J}}
\newcommand{\hhat}{\widehat{h}}
\newcommand{\ghat}{\widehat{g}}
\newcommand{\yhat}{\widehat{y}}
\newcommand{\Mst}{M^{\star}}
\newcommand{\Yk}{\mathcal{Y}_k}
\newcommand{\good}{\mathcal{G}}
\newcommand{\LS}{L^{S}}
\newcommand{\Llate}{L^{\mathrm{late}}}
\newcommand{\Nph}{N_{\mathrm{ph}}}
\newcommand{\Nrd}{N_{\mathrm{rd}}}
\newcommand{\Nts}{N_{\mathrm{ts}}}
\newcommand{\Nev}{N_{\mathrm{ev}}}
\newcommand{\Ft}{\widetilde{F}}
\newcommand{\Htil}{\widetilde{H}}
\newcommand{\Kt}{\widetilde{K}}
\newcommand{\Kx}{K_{\times}}
\newcommand{\xor}{\mathbin{\triangle}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\bigabs}[1]{\bigl\lvert #1\bigr\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\setlist[enumerate]{itemsep=3pt,topsep=4pt}
\setlist[itemize]{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks

\title{\textbf{A Space-Optimal Approximation Scheme\\ for Matching in Random-Order Streams}}
\author{Yahel Uffenheimer\footnote{Hebrew University of Jerusalem, Rachel and Selim Benin School of Computer Science and Engineering. Correspondence: \texttt{yahelo@cs.huji.ac.il}}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
\noindent
The edges of an $n$-vertex graph arrive one at a time, in a uniformly random order. We read them once and want to output a nearly maximum matching. How much memory do we need?

We show that for every fixed $\eps>0$, $O_\eps(n\log n)$ bits suffice for a $(1-\eps)$-approximation, with any constant success probability. This is optimal in $n$: already a $\tfrac12$-approximation requires $\Omega(n\log n)$ bits. The first one-pass $(1-\eps)$-approximation in this model was given very recently by Farhadi, Hajiaghayi and Mahdavi. Their space bound is $n(\log n)^{C_\eps}$, where the exponent $C_\eps$ depends on $\eps$. Whether one exponent can serve every $\eps$ remained open. We answer it in the affirmative, with the smallest exponent possible, which is one.

The proof is self-contained and builds upon the recent proof of Farhadi, Hajiaghayi and Mahdavi. It replaces concentration bounds, which are only useful when the maximum matching is polylogarithmically large, by a first-moment analysis in which every failure is charged against the size of the maximum matching. A second ingredient, which we call late windows, removes the need to maintain logarithmically many guesses for the length of the stream.
\end{abstract}

\paragraph{AI Disclosure.} The proof and draft were generated by Claude with Codex and author supervision and guidance.

\thispagestyle{empty}
\newpage
\setcounter{page}{1}

\section{Introduction}

A matching is a set of edges, no two of which share a vertex. Finding a maximum matching is one of the oldest problems in combinatorial optimization. It models the assignment of jobs to machines, of students to schools, and of advertisements to slots. Since the work of Edmonds~\cite{Edm65} we know how to solve it in polynomial time, provided that the graph is in front of us.

In this paper the graph is not in front of us. Its edges arrive one at a time. We see each of them once, and we cannot remember all of them. This is the \emph{semi-streaming} model of Feigenbaum, Kannan, McGregor, Suri and Zhang~\cite{FKMSZ05}. The graph has $n$ vertices, and the algorithm has roughly $n$ bits of memory, up to polylogarithmic factors. This is the natural scale for the problem, since writing down a matching already takes about $n\log n$ bits. With $n\log n$ bits we can remember a constant number of edges per vertex, while a dense graph has about $n$ edges per vertex.  

There is one obvious algorithm. Keep an edge whenever both of its endpoints are still free. At the end we hold a maximal matching (no edge can be added), and a maximal matching has at least half as many edges as a maximum one (matching of maximum size). For two decades it was not known whether a single pass can do any better. Assadi, Jiang and Xiang~\cite{AJX26a,AJX26b} recently proved that it cannot: if the order of the edges is chosen by an adversary, then no one-pass algorithm with $n\cdot\mathrm{polylog}(n)$ space achieves a ratio of $\frac12+\gamma$, for any constant $\gamma>0$. Their result completed a line of lower bounds that began with Goel, Kapralov and Khanna~\cite{GKK12}; see also~\cite{Kap21}.

The adversary in this statement has two powers. It chooses the graph, and it chooses the order in which the graph is presented. Suppose we take away the second power. The graph is still arbitrary, but its edges are shuffled uniformly at random before we see them. This is the \emph{random-order} model. It asks whether the hardness of a problem lies in the input or in the way the input is arranged, and it is a reasonable model for data that was collected in no particular order.

For matching, the order turns out to matter a great deal. Konrad, Magniez and Mathieu~\cite{KMM12} were the first to go beyond $\frac12$ in random order, and the ratio was then improved several times~\cite{Kon18,GKMS19,FHMRR20}. Assadi, Bateni, Bernstein, Mirrokni and Stein~\cite{ABBMS19} reached almost $\frac23$ with about $n^{1.5}$ space, and Bernstein~\cite{Ber20} brought the space down to $n\cdot \mathrm{polylog}(n)$. The value $\frac23$ looked like a natural barrier for the techniques involved. Assadi and Behnezhad~\cite{AB21} crossed it, by a small absolute constant, and asked whether a $(1-\eps)$-approximation is possible. Very recently, Farhadi, Hajiaghayi and Mahdavi~\cite{FHMa26} gave a positive answer. For every fixed $\eps>0$ they compute a $(1-\eps)$-approximation in one pass over a random-order stream, in general graphs and even with edge weights.\footnote{The authors of~\cite{FHMa26} also report a formal verification of their main theorem in Lean.} \Cref{tab:history} summarizes this history.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llll@{}}
\toprule
& ratio & space & \\
\midrule
Greedy & $1/2$ & $O(n\log n)$ bits & any order\\
Konrad, Magniez, Mathieu~\cite{KMM12} & $1/2+c$ & $n\,\mathrm{polylog}(n)$ & \\
Konrad~\cite{Kon18} & $0.539$ & $n\,\mathrm{polylog}(n)$ & bipartite\\
Gamlath, Kale, Mitrovi\'c, Svensson~\cite{GKMS19} & $0.506$ & $n\,\mathrm{polylog}(n)$ & \\
Farhadi, Hajiaghayi, Mai, Rao, Rossi~\cite{FHMRR20} & $6/11$ & $n\,\mathrm{polylog}(n)$ & $3/5$ if bipartite\\
Assadi, Bateni, Bernstein, Mirrokni, Stein~\cite{ABBMS19} & $2/3-\eps$ & $n^{1.5}\,\mathrm{polylog}(n)$ & \\
Bernstein~\cite{Ber20} & $2/3-\eps$ & $n\,\mathrm{polylog}(n)$ & \\
Assadi, Behnezhad~\cite{AB21} & $2/3+\eps_0$ & $n\,\mathrm{polylog}(n)$ & $\eps_0$ a fixed constant\\
Farhadi, Hajiaghayi, Mahdavi~\cite{FHMa26} & $1-\eps$ & $n(\log n)^{C_\eps}$ & also weighted\\
\textbf{This paper} & $1-\eps$ & $O_\eps(n\log n)$ bits & optimal in $n$\\
\bottomrule
\end{tabular}
\caption{One-pass algorithms for maximum matching when the edges arrive in random order. All rows except the first require random order. The bounds are for unweighted graphs; for weighted graphs see also~\cite{GKMS19,HW24}.}
\label{tab:history}
\end{table}

So a single pass is enough for every constant accuracy. What does accuracy cost? The space bound in~\cite{FHMa26} is $n(\log n)^{C_\eps}$, where the exponent $C_\eps$ depends on $\eps$. Every improvement in the accuracy may be paid for with another power of $\log n$. This is familiar from approximation schemes in the offline world. There, one distinguishes between running times such as $n^{f(1/\eps)}$, where the accuracy sits in the exponent, and $f(1/\eps)\cdot n^{O(1)}$, where it is only a multiplicative constant. The second kind is a much stronger statement, and usually it says something about the structure of the problem. The same distinction is meaningful here. Formally, we study the following question:

\begin{quote}
\emph{Is there a constant $c$, a function $g$, and a single one-pass algorithm, that for every $\eps>0$ computes a $(1-\eps)$-approximate maximum matching in random-order streams, with probability at least $2/3$, using $g(1/\eps)\cdot n\cdot (\log n)^{c}$ bits?}
\end{quote}

The order of the quantifiers is the whole point. The exponent $c$ has to be chosen before $\eps$.
In this paper we answer the question: such an algorithm exists, and $c=1$ is enough. Since $c<1$ is impossible, this settles the dependence of the space on $n$.

\Cref{sec:overview} states the results and explains the ideas behind them. It is meant to be read without any background. \Cref{sec:prelim} collects the definitions and the standard tools. \Cref{sec:partial,sec:sampling,sec:prices} develop the three components of the algorithm: local rules on a partially observed graph, the sampling lemma, and prices. \Cref{sec:known} combines them into an algorithm for streams of known length, and \cref{sec:unknown} removes this assumption and bounds the space. \Cref{sec:lower} contains the lower bound, and \cref{sec:discussion} discusses what remains open.

\section{Results and Technical Overview}\label{sec:overview}

\subsection{Results}

Let $\nu(G)$ be the size of a maximum matching in $G$. Our main result is the following.

\begin{theorem}[Main theorem]\label{thm:main}
There are a randomized one-pass streaming algorithm and a computable function $g$ with the following properties. Let $n\ge 2$, let $\eps,\delta\in(0,\frac12]$ be rational, and let $G$ be a simple graph on $n$ vertices whose edges arrive in a uniformly random order. The algorithm is given $n$, $\eps$ and $\delta$, but not the number of edges.
\begin{enumerate}[label=(\roman*)]
\item For every arrival order and every outcome of its coins, it uses at most $g(1/\eps,1/\delta)\cdot n\log n$ bits of memory.
\item For every arrival order and every outcome of its coins, it outputs a matching of $G$.
\item With probability at least $1-\delta$, this matching has at least $(1-\eps)\,\nu(G)$ edges.
\end{enumerate}
\end{theorem}

Taking $\delta=\frac13$ answers the question from the introduction with $c=1$. Note that the space bound is a worst-case bound. An unlucky order can hurt the size of the matching, but not the memory. The exponent cannot be improved.

\begin{theorem}[Lower bound]\label{thm:lower}
Let $n\ge 4$ be even and let $\eps\in(0,\frac12]$. Consider a one-pass algorithm with the following guarantee: for every graph $G$ on $n$ vertices whose edges arrive in a uniformly random order, it outputs with probability at least $\frac23$ a matching of $G$ with at least $(1-\eps)\nu(G)$ edges. Then on some input it uses at least $\frac n4\log\frac n2-2$ bits of memory.
\end{theorem}

The dependence on $\eps$ is another matter. Assadi and Behnezhad~\cite{AB21} showed that $g$ cannot be as small as $\exp((1/\eps)^{0.99})$, even if we allow more logarithmic factors. Our function $g$ is much larger than that. We return to this in \cref{sec:discussion}.

In the rest of this section we explain how the algorithm works. The overall architecture, which consists of prices, a potential function, trimming, polynomial surrogates and a sweep over degree scales, comes from the work of Farhadi, Hajiaghayi and Mahdavi~\cite{FHMa26}. We describe it in \cref{sec:ov-before,sec:ov-prices,sec:ov-count,sec:ov-general}, in the simpler setting of unweighted graphs. The two ideas that are new here, and that bring the space down to $O_\eps(n\log n)$, are described in \cref{sec:ov-first,sec:ov-length}.

\subsection{Choosing edges before they arrive}\label{sec:ov-before}

Here is a graph that explains the difficulty. Take two sets $A$ and $B$ of $n/4$ vertices each, and connect every vertex of $A$ to every vertex of $B$. Then attach a private leaf to each vertex of $A\cup B$. See \cref{fig:pendant}. The maximum matching uses the $n/2$ leaf edges. Without them, the best matching has only $n/4$ edges.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=0.92,
   v/.style={circle,fill=ink,inner sep=1.7pt},
   leaf/.style={circle,draw=accent,fill=white,inner sep=1.5pt,line width=0.8pt}]
 \foreach \i in {1,...,6}{\foreach \j in {1,...,6}{\draw[pale,line width=0.45pt] (0,-0.62*\i)--(3.6,-0.62*\j);}}
 \foreach \i in {1,...,6}{
   \draw[accent,line width=1.3pt] (-1.5,-0.62*\i)--(0,-0.62*\i);
   \draw[accent,line width=1.3pt] (3.6,-0.62*\i)--(5.1,-0.62*\i);
   \node[v] at (0,-0.62*\i) {}; \node[v] at (3.6,-0.62*\i) {};
   \node[leaf] at (-1.5,-0.62*\i) {}; \node[leaf] at (5.1,-0.62*\i) {};}
 \node[ink] at (0,0.0) {$A$}; \node[ink] at (3.6,0.0) {$B$};
 \node[accent] at (-1.5,0.0) {\small leaves}; \node[accent] at (5.1,0.0) {\small leaves};
\end{tikzpicture}
\caption{A complete bipartite graph with a private leaf at every vertex. The $n/2$ leaf edges form the unique maximum matching, but they are a $\Theta(1/n)$ fraction of all edges.}
\label{fig:pendant}
\end{figure}

There are about $n^2/16$ edges, and only $n/2$ of them are leaf edges. If we store $n\,\mathrm{polylog}(n)$ edges at random, only $\mathrm{polylog}(n)$ of them will be leaf edges, and we lose half of the optimum. So the algorithm has to give preference to leaf edges. Since a typical leaf edge is surrounded by edges that look more or less the same when they arrive, it has to know \emph{in advance} that edges at certain vertices are valuable.

In random order this is conceivable. A short prefix of the stream is a random sample of the whole graph, and it can be used for training. In this example it reveals the degrees, and the degrees reveal the leaves. In general, we want to use a short prefix to fix a \emph{rule}. A rule assigns to every future edge a probability, which depends on its endpoints, and every future edge is kept with its probability. The edges of the optimal matching that arrive during the training are lost, but these are few. The question is which rule to use.

\subsection{Prices}\label{sec:ov-prices}

Assume for now that $G$ is bipartite. Let $K$ be the set of edges that we have decided to keep so far, and suppose that it is not good enough, say $\nu(K)<(1-\eps)\nu(G)$. Which edges are missing?

Linear programming duality gives a clean answer. By K\H{o}nig's theorem, $K$ has a vertex cover of size $\nu(K)$. Think of it as a system of prices: a vertex in the cover has price $1$, and every other vertex has price $0$. Every edge of $K$ is \emph{covered}, in the sense that the prices of its two endpoints add up to at least $1$. Now look at a maximum matching $\Mst$ of $G$. Its edges are disjoint, so the prices along $\Mst$ add up to at most $\nu(K)<(1-\eps)\abs{\Mst}$. Hence a constant fraction of the edges in $\Mst$ is not covered. These edges are missing from $K$, and the prices reveal it. So an \emph{underpriced} edge, one whose prices add up to less than $1$, is a good candidate to keep.

We cannot keep all of them. When $K$ is empty all prices are $0$, and the whole graph is underpriced. What we can hope for is to keep a sparse set of underpriced edges that contains a large matching, compute new prices, and repeat. For this to end quickly we need a measure of progress. We replace the vertex cover by the minimizer of a smooth function,
\[
 f_K(y)\;=\;\sum_{v}\Bigl(y_v+\tfrac{\mu}{2}y_v^2\Bigr)+\tfrac{1}{2\tau}\sum_{uv\in K}\bigl[1-y_u-y_v\bigr]_+^2 ,
\]
where $\mu$ and $\tau$ are small constants. The first sum is essentially the total price, and the second one punishes edges that are not covered. The minimum value of $f_K$ is our potential. It is always at most about $\nu(G)$, and it increases by $\Omega_\eps(\nu(G))$ whenever we add to $K$ a matching of $\Omega_\eps(\nu(G))$ underpriced edges. So a constant number of rounds is enough.

The smooth version has a second advantage, which will be very important. If $K$ has bounded degree, then a constant number of gradient descent steps, started from $0$, computes the prices up to a small error. In each step a vertex only looks at the prices of its neighbors. Therefore the price of a vertex is a \emph{local} function: it depends only on the part of $K$ within a constant distance.

\subsection{Counting neighbors that we cannot recognize}\label{sec:ov-count}

Round the prices to a constant-size grid, and fix a threshold for each side of the bipartite graph, such that the two thresholds add up to less than $1$. Call a vertex \emph{eligible} if its price is at most the threshold of its side. Every edge between two eligible vertices is underpriced. Since there are only constantly many pairs of thresholds, we can treat each pair separately. We arrive at the following task. Let $J$ be the set of edges that have not arrived yet and do not belong to $K$, and let $F$ be the set of eligible vertices. We want a rule that keeps only $O(\nu(G))$ edges of $J$, and whose kept edges contain a matching between eligible vertices that is almost, up to a constant factor, as large as the best one.

If we knew $F$, this would be a standard exercise in fractional matchings. Go over the degree scales $D=n,\frac{n}{1+\theta},\frac{n}{(1+\theta)^2},\dots$, down to a constant. All vertices start as active. At scale $D$, add a weight of about $\theta/D$ to every edge between two active vertices. Once the edges at a vertex have total weight $1$, the vertex is saturated and retires. A vertex that is not saturated by the end has only few active neighbors. So we keep every edge between two vertices that remain active, and we keep any other edge with probability equal to its weight. Since no vertex carries a weight much larger than $1$, the number of kept edges is small. Since the vertices that retire carry a weight of about $1$, the kept edges contain a large matching. The only information that we need about a vertex is how many active neighbors it has at the current scale $D$. This number can be read off a short piece of the stream: in a $q$ fraction of the stream, a vertex with $D$ neighbors will meet about $qD$ of them.

The problem is that we do not know $F$. To know whether a vertex is eligible we need its price, and the price depends on the edges of $K$ around it. But $K$ is the set of edges that we have \emph{decided} to keep. Some of them have arrived and are stored. The others are only promised to us by the rules that we have fixed, and we do not know what they are. See \cref{fig:promised}. In the short piece of the stream that we are willing to spend on training, we only see a small random part of $K$. A particular edge of $K$ shows up there with probability $q$, so for a single vertex there is no way to tell.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=12.6cm,y=1cm]
 \fill[cool!14] (0.42,-0.34) rectangle (0.53,0.34);
 \draw[ink,line width=0.9pt,-{Stealth[length=6pt]}] (0,0)--(1.03,0);
 \foreach \x in {0,1}{\draw[ink] (\x,-0.1)--(\x,0.1);}
 \node[below,ink] at (0,-0.13) {\small $0$}; \node[below,ink] at (1,-0.13) {\small $1$};
 \foreach \x in {0.035,0.09,0.11,0.17,0.215,0.26,0.31,0.335,0.395}{\node[circle,fill=ink,inner sep=1.9pt] at (\x,0) {};}
 \foreach \x in {0.58,0.62,0.66,0.71,0.735,0.79,0.84,0.89,0.915,0.96}{\node[circle,draw=ink,fill=white,inner sep=1.7pt,line width=0.7pt] at (\x,0) {};}
 \foreach \x in {0.45,0.505}{\node[circle,draw=accent,fill=accent!35,inner sep=1.9pt,line width=0.9pt] at (\x,0) {};}
 \foreach \x in {0.17,0.335}{\draw[accent,line width=1pt] (\x,0) circle (4.1pt);}
 \draw[ink,densely dashed] (0.42,-0.75)--(0.42,0.55);
 \node[below,ink] at (0.42,-0.72) {\small now, time $t$};
 \draw[decorate,decoration={brace,amplitude=4pt},ink] (0.0,0.5)--(0.41,0.5) node[midway,above=4pt] {\small arrived, stored};
 \draw[decorate,decoration={brace,amplitude=4pt},ink] (0.43,0.5)--(1.0,0.5) node[midway,above=4pt] {\small promised, not yet known to us};
 \node[below,cool] at (0.485,-0.3) {\scriptsize $q(1-t)$};
\end{tikzpicture}
\caption{The edges of the kept set $K$, placed on the time axis. At time $t$ only some of them have arrived. To obtain a uniform sample of $K$ at rate $q$, we wait for a $q$ fraction of the remaining time and take the edges of $K$ that arrive (shaded), together with each stored edge with probability $q$ (circled).}
\label{fig:promised}
\end{figure}

The way out, and the heart of~\cite{FHMa26}, is that we do not need to know \emph{which} of our neighbors are eligible. We only need to know \emph{how many} of them are. This is a sum with about $D$ terms. To estimate a sum it is enough to have an unbiased estimator for each term, even a very noisy one, provided that the terms are close to independent.

So let $w$ be a neighbor, and let $\one_F(w)$ be the indicator that it is eligible. Suppose for a moment that this indicator can be written as a polynomial of constant degree in the indicators of the edges of $K$ near $w$, that is,
\[
 \one_F(w)\;=\;\sum_{Y}\beta(Y)\cdot \one[Y\subseteq K],
\]
where $Y$ ranges over sets of at most $k$ edges near $w$. Sample every edge of $K$ with probability $q$. A set $Y$ is fully sampled with probability $q^{\abs Y}$. Hence, if we replace $\one[Y\subseteq K]$ by $q^{-\abs Y}$ times the indicator that $Y$ is fully sampled, we get an unbiased estimator for $\one_F(w)$. See \cref{fig:estimate}. It may be as large as $q^{-k}$. But if we sample at rate $q=D^{-\varphi}$ for a tiny constant $\varphi$, then $q^{-k}=D^{\varphi k}$ is much smaller than $\sqrt D$, and averaging over $D$ neighbors takes care of the noise. As the scale $D$ decreases, we have to sample a little more. By the time $D$ is a constant we stop, and the total fraction of the stream that was spent on training is still small.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95,
  v/.style={circle,fill=ink,inner sep=1.9pt},
  yes/.style={circle,fill=cool,inner sep=2.4pt},
  no/.style={circle,draw=cool,fill=white,inner sep=2.2pt,line width=0.9pt},
  sm/.style={circle,fill=ink!70,inner sep=1.1pt}]
 \node[v,label=above:{$v$}] (v) at (0,0) {};
 \foreach \x/\t [count=\i] in {-5.0/yes,-3.0/no,-1.0/yes,1.0/yes,3.0/no,5.0/yes}{
    \node[\t] (w\i) at (\x,-1.25) {};
    \draw[pale,line width=0.9pt] (v)--(w\i);}
 \draw[ink,line width=1.2pt] (v)--(w2); \draw[ink,line width=1.2pt] (v)--(w4); \draw[ink,line width=1.2pt] (v)--(w5);
 \foreach \i in {1,...,6}{
    \coordinate (c\i) at ($(w\i)+(0,-0.15)$);
    \node[sm] (a\i) at ($(w\i)+(-0.52,-0.85)$) {};
    \node[sm] (b\i) at ($(w\i)+(0.0,-0.95)$) {};
    \node[sm] (d\i) at ($(w\i)+(0.52,-0.85)$) {};
    \node[sm] (e\i) at ($(w\i)+(-0.3,-1.6)$) {};
    \node[sm] (f\i) at ($(w\i)+(0.42,-1.6)$) {};}
 \foreach \i/\A/\B/\C/\D/\F in {1/1/0/0/1/0,2/1/1/0/0/1,3/0/0/1/0/0,4/0/1/1/0/1,5/1/0/0/0/0,6/0/0/0/1/1}{
    \foreach \p/\q/\on in {w\i/a\i/\A,w\i/b\i/\B,w\i/d\i/\C,a\i/e\i/\D,d\i/f\i/\F}{
      \ifnum\on=1 \draw[accent,line width=1.3pt] (\p)--(\q);\else \draw[pale,densely dashed,line width=0.7pt] (\p)--(\q);\fi}}
 \foreach \i in {1,...,6}{\foreach \p in {a,b,d,e,f}{\node[sm] at (\p\i) {};}}
 \draw[decorate,decoration={brace,amplitude=4pt},ink] (6.1,-1.35)--(6.1,-2.95) node[midway,right=5pt,align=left] {\small edges of $K$\\[-1pt]\small near the neighbors};
\end{tikzpicture}
\caption{Estimating the number of eligible neighbors of $v$. Filled neighbors are eligible and hollow ones are not, but we cannot tell them apart: eligibility depends on edges of $K$, most of which are hidden (dashed). From the sampled edges (red) we compute for every neighbor an unbiased estimate of its eligibility. Each estimate is useless on its own. Their sum, over the neighbors that $v$ meets in the next piece of the stream (black), is accurate.}
\label{fig:estimate}
\end{figure}

It remains to express eligibility as a polynomial of constant degree. In a graph of bounded degree, every function of a constant-radius neighborhood is such a polynomial, since there are only constantly many edges around. The kept set $K$ does not have bounded degree, but it can be trimmed. Sample every edge of $K$ with a small probability $p$, and delete all the endpoints of the sampled edges. Then delete all vertices whose degree is still above a constant $d$. This destroys only a small fraction of a matching, and leaves a graph $\Ko$ of maximum degree $d$.

There is one more obstacle. Whether an edge survives in $\Ko$ depends on whether the degrees of its endpoints are at most $d$, and the function $\one[\,\cdot\le d\,]$ is not a polynomial. We replace it by one. Chebyshev polynomials provide a polynomial $\cut$ that approximates $\one[j\le d]$, with an error that is tiny when the degree $j$ is small and that grows at an exponential rate $e^{\zeta j}$, for a rate $\zeta$ as small as we like. Here the random sample pays off for the second time. A vertex of degree $j$ avoids being an endpoint of a sampled edge with probability only $(1-p)^j$. So the error grows slowly with $j$, the number of surviving vertices drops quickly with $j$, and the product is small.

\subsection{General graphs}\label{sec:ov-general}

Prices need bipartite graphs, because K\H{o}nig's theorem does. To handle a general graph, color the vertices by two colors at random, and keep only edges with two different colors. This loses half of the optimum, so it cannot be used directly. It can be used to \emph{improve} a matching. Let $M$ be a nearly maximum matching in the trimmed graph $\Ko$, and suppose that $M$ is much smaller than $\nu(G)$. Then there are many short augmenting paths for $M$. A path of length $\ell$ is properly colored with probability $2^{-\ell}$, so a constant fraction of these paths survives the coloring. We freeze the edges of $M$ whose endpoints got the same color, we put them aside with their endpoints, and we work with the bipartite graph on the remaining vertices. There, the algorithm above finds almost as many edges as the surviving augmentations can offer. Together with the frozen edges, this is an improvement over $M$ by a constant fraction of $\nu(G)$. A constant number of such phases is enough.

A nearly maximum matching in a bounded-degree graph can be computed by a local rule as well, by an observation that goes back to Nguyen and Onak~\cite{NO08}. So eligibility remains a local function, and everything we said about polynomials still applies.

\subsection{First moments instead of concentration}\label{sec:ov-first}

We now come to the first new ingredient. Where does a power of $\log n$ that depends on $\eps$ come from?

Look again at the trimming. A vertex of degree $j$ survives with probability $(1-p)^j$. There may be $n$ vertices. If we insist that no vertex of high degree survives, then ``high'' has to mean at least $\frac1p\log n$. So at this point the degrees are bounded only by $O(\log n)$. Our polynomials have some constant degree $k$, which depends on $\eps$. When a single edge of $K$ is changed, they may change by as much as $(\log n)^{\Theta(k)}$. Suppose we want to claim that, with high probability, a sum of such polynomials is within $\gamma\,\nu(G)$ of its expectation. Then $\nu(G)$ itself has to be larger than a power of $\log n$, and this power grows with $k$. Indeed, the concentration arguments in~\cite{FHMa26} are stated for graphs in which $\nu(G)$ is larger than a certain power of $\log n$. Graphs with a smaller matching are stored in full. This is possible, since a graph has at most $2n\,\nu(G)$ edges. But it takes $n(\log n)^{C_\eps}$ bits, with an exponent that depends on $\eps$.

Our approach is not to insist. Vertices of high degree will survive, here and there, and estimates will fail. We only ask for the \emph{expected} total damage, and we measure it against $\nu(G)$ and not against $n$. There are at most $2\abs K/j$ vertices of degree at least $j$ in $K$, and $\abs K=O(\nu(G))$. So the expected number of survivors of degree $j$ is at most $O(\nu(G))\cdot(1-p)^j$. Suppose that a survivor of degree $j$ causes damage that is polynomial in $j$, or even slightly exponential in $j$. Then the total expected damage is
\[
 O(\nu(G))\cdot\sum_{j}(1-p)^{j}\cdot \mathrm{poly}(j)\;=\;O(\nu(G)),
\]
with no logarithms, and with a constant that we can make as small as we need. We formulate this as a statement about embedded trees, the \emph{surviving trees} lemma (\cref{lem:trees}), and essentially all our error bounds follow from it. Markov's inequality then turns the expectation into a statement that holds with constant probability.

The same principle controls the sweep over the scales. At scale $D$, the estimate at a vertex fails with probability about $e^{-\sqrt D}$. When $D$ is a large constant this has nothing to do with $1/n$, and many vertices will fail. But at each scale only $O(\nu(G))$ vertices matter, so the vertices that fail are about an $e^{-\sqrt D}$ fraction of $\nu(G)$. This beats any polynomial in $D$, and the possible damage of a failing vertex at scale $D$ is polynomial in $D$.

As a result, the whole analysis works as soon as $\nu(G)$ is larger than some constant $r_0(\eps,\delta)$. If $\nu(G)$ is smaller, then $G$ has at most $2r_0n$ edges, and we simply store it. The price is that the success probability is a constant and not $1-1/n$. Only two events in the whole proof use concentration in $\nu(G)$, and both of them have influences bounded by absolute constants.

\subsection{An unknown stream length}\label{sec:ov-length}

The algorithm described so far has to know the length $m$ of the stream, in order to know how long a ``$q$ fraction of the remaining stream'' is. The standard remedy is to guess. Run one copy of the algorithm for each guess $m_i\approx(1+\eta)^i$, where the $i$-th copy only looks at the first $m_i$ edges, and at the end use the copy with the largest guess $m_i\le m$. It misses at most an $\eta$ fraction of the stream. But there are $\Theta(\frac1\eta\log n)$ guesses. All copies are active from the first edge on, and this costs another factor of $\log n$.

The second new ingredient is a simple way to avoid this. The $i$-th copy does not have to start at the beginning. If it ignores the first $\eta m_i$ edges, then it loses another $\eta$ fraction of the optimum, since the order is random. So the $i$-th copy only needs to be awake in the \emph{late window} that consists of the positions in $(\eta m_i,m_i]$. See \cref{fig:windows}. At position $t$, the copies that are awake are those with $t\le m_i<(t+1)/\eta$. There are $O(\frac1\eta\log\frac1\eta)$ of them, independently of $n$. When a copy finishes, it writes its matching over the matching of the previous copy, and it is erased.

Farhadi, Hajiaghayi and Monemizadeh~\cite{FHMo26} used short disjoint intervals in a similar way to \emph{estimate} the size of a maximum matching. To output a matching the window has to contain almost the entire prefix. So the windows necessarily overlap, and the point is that they overlap only constantly many times.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=0.36cm]
 \foreach \i in {0,...,13}{
   \pgfmathsetmacro{\e}{2.2+0.78*\i}
   \pgfmathsetmacro{\s}{max(0,\e-3.1)}
   \pgfmathsetmacro{\y}{-\i}
   \draw[pale,line width=2.4pt] (0,\y)--(\s,\y);
   \pgfmathtruncatemacro{\live}{(\s<7.35 && \e>7.35)?1:0}
   \ifnum\live=1 \draw[accent,line width=4.2pt] (\s,\y)--(\e,\y);
   \else \draw[cool!65,line width=4.2pt] (\s,\y)--(\e,\y);\fi}
 \draw[ink,densely dashed,line width=0.9pt] (7.35,1.0)--(7.35,-13.9);
 \node[ink,above] at (7.35,0.9) {\small position $t$};
 \draw[ink,line width=0.9pt,-{Stealth[length=6pt]}] (0,-14.6)--(13.3,-14.6) node[below left=2pt] {\small position in the stream (log scale)};
 \node[ink,left] at (0,0) {\small guess $m_0$}; \node[ink,left] at (0,-6.5) {$\vdots$};
\end{tikzpicture}
\caption{Late windows. Each row is a guess $m_i$ for the length of the stream. The standard approach runs the $i$-th copy on the whole prefix (gray and colored). We run it only on the window $(\eta m_i,m_i]$ (colored). On a logarithmic scale all windows have the same length, so only a constant number of them contain a given position (red).}
\label{fig:windows}
\end{figure}

What remains is to count bits. We store $O_\eps(n)$ edges, which takes $O_\eps(n\log n)$ bits. The sweep over the scales has $O_\eps(\log n)$ stages, and every vertex accumulates a sum of rational numbers, one per stage. In general, the common denominator of $\log n$ rational numbers with $\log n$ bits each could have $\log^2n$ bits. But the weights at the different scales form a geometric progression with a rational ratio, so they share a denominator with $O_\eps(\log n)$ bits. Every register has $O_\eps(\log n)$ bits, and \cref{thm:main} follows.

\section{Preliminaries}\label{sec:prelim}

\subsection{Graphs and matchings}

All graphs are simple and have the vertex set $V=[n]=\{1,\dots,n\}$. Since the vertex set is always the same, we identify a graph with its set of edges. In particular, $\abs\Gamma$ is the number of edges of $\Gamma$, and we write $\Gamma\subseteq G$ and $\Gamma\cup\Gamma'$ in the obvious sense. When we say that a vertex is \emph{deleted}, we mean that all edges at this vertex are deleted. The vertex itself stays, as an isolated vertex. An edge \emph{avoids} a set $X\subseteq V$ if none of its endpoints is in $X$. We write $d_\Gamma(v)$ for the degree of $v$ in $\Gamma$, and $\Gamma[S]$ for the set of edges of $\Gamma$ with both endpoints in $S$. All logarithms denoted by $\log$ are to base $2$.

A \emph{matching} is a set of pairwise disjoint edges, and $\nu(\Gamma)$ is the maximum size of a matching in $\Gamma$. A \emph{vertex cover} of $\Gamma$ is a set of vertices that contains at least one endpoint of every edge.

\begin{fact}\label{fact:cover}
Every graph $\Gamma$ has a vertex cover of size at most $2\nu(\Gamma)$. Consequently $\abs\Gamma\le 2n\,\nu(\Gamma)$.
\end{fact}
\begin{proof}
Take a maximal matching $M$. Every edge of $\Gamma$ shares a vertex with $M$, since otherwise it could be added to $M$. So the $2\abs M\le2\nu(\Gamma)$ endpoints of $M$ are a vertex cover. Each of them covers fewer than $n$ edges.
\end{proof}

A vertex cover always has at least $\nu(\Gamma)$ vertices, because it contains an endpoint of each edge of a maximum matching. In bipartite graphs this is tight.

\begin{theorem}[K\H{o}nig~\cite{Kon31}]\label{thm:konig}
A bipartite graph $\Gamma$ has a vertex cover of size exactly $\nu(\Gamma)$.
\end{theorem}

Let $M$ be a matching. An \emph{$M$-augmenting path} is a path whose edges alternate between edges outside $M$ and edges of $M$, and whose two end vertices are not covered by $M$. Exchanging the edges of $M$ on the path with the other edges of the path gives a matching with one more edge. We say that we \emph{flip} the path. The following is a standard fact, which goes back to Hopcroft and Karp~\cite{HK73}: if a matching is far from maximum, then it has many short augmenting paths.

\begin{lemma}\label{lem:augment}
Let $M,M'$ be matchings with $\abs M\le\abs{M'}\le r$, and suppose that $\abs{M'}-\abs M\ge\beta r$ for some $\beta\in(0,1]$. Then $M\xor M'$ contains at least $\beta r/2$ pairwise vertex-disjoint $M$-augmenting paths, each with at most $4/\beta$ edges.
\end{lemma}
\begin{proof}
Every vertex has degree at most $2$ in $M\xor M'$. So the components of $M\xor M'$ are paths and cycles, and edges of $M$ and $M'$ alternate along them. A component contains at most one more edge of $M'$ than of $M$, and it does so only if it is an $M$-augmenting path. Hence at least $\beta r$ of the components are $M$-augmenting paths. There are at most $2r$ edges in total, so fewer than $\beta r/2$ components have more than $4/\beta$ edges.
\end{proof}

\subsection{The model}

The input is a graph $G$ with $m$ edges. It is fixed in advance, and its edges arrive in a uniformly random order. The algorithm knows $n$, $\eps$ and $\delta$. It does not know $m$. It reads the stream once, and at the end it produces its output from the content of its memory.

Memory is counted in bits. It includes everything that the algorithm remembers: edges, counters, and random bits that are used more than once. Fresh random bits are free. We say that an algorithm uses $s$ bits if it never uses more than $s$ bits, for every arrival order and every outcome of its coins. We do not optimize the running time. For fixed $\eps$ and $\delta$, it will be polynomial in $n$.

Replacing $\eps$ by $1/\ceil{1/\eps}$, and $\delta$ by $1/\ceil{1/\delta}$, only makes the task harder. So we assume that $1/\eps$ and $1/\delta$ are integers.

Throughout the paper, a \emph{constant} is a positive number that depends only on $\eps$ and $\delta$. Later we will fix many constants, one after the other, and each of them may depend on those that were fixed before it. We write $C$ for a constant whose exact value does not matter. It may change from line to line. A statement of the form ``for $D$ large enough'' always refers to an inequality between explicit elementary functions, in which one side is a polynomial in $D$ and the other one decays faster.

\begin{remark}\label{rem:computable}
The function $g$ in \cref{thm:main} has to be computable. This will be clear from the proof, and we only comment on it here. Each of our constants has to satisfy finitely many inequalities, with explicit coefficients. Each inequality says that $Cx^{-a}\le c$, or that $Cx^{a}e^{-cx^{b}}\le c'$, for all $x\ge x_0$, where $a,b,c,c',C>0$ are given. A suitable value of $x_0$ can be computed from them. So all constants can be computed from $1/\eps$ and $1/\delta$.
\end{remark}

\subsection{Probabilistic tools}

We use Markov's inequality, $\Pr[X\ge a]\le\E[X]/a$ for $X\ge0$ and $a>0$, and Chebyshev's inequality, $\Pr[\abs{X-\E X}\ge a]\le\Var(X)/a^2$. We write $\Bin(N,q)$ for the binomial distribution. The following bounds are standard, see~\cite{DP09}.

\begin{theorem}[Chernoff bounds]\label{thm:chernoff}
Let $X\sim\Bin(N,q)$.
\begin{enumerate}[label=(\alph*)]
\item For $0\le a\le 1$ we have $\Pr[X\le(1-a)qN]\le\exp(-a^2qN/2)$.
\item For every $\lambda\ge qN$ we have $\Pr[X\ge2\lambda]\le\exp(-\lambda/3)$.
\end{enumerate}
\end{theorem}

The last tool is a concentration inequality for functions of independent random variables. It says that if no single variable has much influence on the function, then the function is close to its expectation.

\begin{theorem}[McDiarmid~\cite{McD89}]\label{thm:mcdiarmid}
Let $X_1,\dots,X_N$ be independent random variables, and let $f$ be a real function such that changing the value of $X_i$ alone changes $f(X_1,\dots,X_N)$ by at most $c_i$. Then, for every $\lambda>0$,
\[
\Pr\bigl[f\le\E f-\lambda\bigr]\le\exp\Bigl(-\frac{2\lambda^2}{\sum_ic_i^2}\Bigr),
\qquad
\Pr\bigl[f\ge\E f+\lambda\bigr]\le\exp\Bigl(-\frac{2\lambda^2}{\sum_ic_i^2}\Bigr).
\]
\end{theorem}

\subsection{Chebyshev polynomials}

The Chebyshev polynomial $T_m$ is the polynomial of degree $m$ that satisfies $T_m(\cos\alpha)=\cos(m\alpha)$. It also satisfies $T_m(\cosh\alpha)=\cosh(m\alpha)$. Equivalently, $T_0(x)=1$, $T_1(x)=x$ and $T_{m+1}(x)=2xT_m(x)-T_{m-1}(x)$, so $T_m$ has integer coefficients. Chebyshev polynomials are the standard tool for approximating threshold functions by polynomials of low degree, see for example~\cite{NS94}. They are useful because they are bounded on $[-1,1]$ and grow very fast right outside of this interval.

\begin{fact}\label{fact:cheb}
Let $m\ge1$.
\begin{enumerate}[label=(\alph*)]
\item If $\abs x\le1$ then $\abs{T_m(x)}\le1$.
\item If $\abs x\ge1$ then $\abs{T_m(x)}\le(2\abs x)^m$.
\item If $0\le u\le1$ then $T_m(1+u)\ge\frac12e^{m\sqrt u}$.
\end{enumerate}
\end{fact}
\begin{proof}
Part (a) is clear from the definition. For (b), write $\abs x=\cosh\alpha$ with $\alpha\ge 0$. Then $\abs{T_m(x)}=\cosh(m\alpha)\le e^{m\alpha}\le(2\cosh\alpha)^m$. For (c), note that $\cosh\sqrt u=1+\frac u2+\frac{u^2}{24}+\dots\le1+u$ for $0\le u\le1$. Since $T_m$ is increasing on $[1,\infty)$, we get $T_m(1+u)\ge T_m(\cosh\sqrt u)=\cosh(m\sqrt u)\ge\frac12e^{m\sqrt u}$.
\end{proof}

\subsection{Strongly convex functions}

Let $f$ be a continuously differentiable function on the cube $[0,1]^V$. It is \emph{$\mu$-strongly convex} if $f(y)-\frac\mu2\lVert y\rVert_2^2$ is convex. Such a function has a unique minimizer $y^*$ on the cube, and
\begin{equation}\label{eq:strong}
f(y)\ge f(y^*)+\tfrac\mu2\lVert y-y^*\rVert_2^2\qquad\text{for all }y\in[0,1]^V.
\end{equation}
Since we minimize over a cube, the partial derivatives do not have to vanish at $y^*$. What is true is that $\partial_vf(y^*)\ge0$ whenever $y^*_v<1$, and $\partial_vf(y^*)\le0$ whenever $y^*_v>0$. In other words, for every $\sigma>0$, the point $y^*$ is a fixed point of the map $y\mapsto\Pi(y-\sigma\nabla f(y))$, where $\Pi$ rounds every coordinate to the nearest point of $[0,1]$.

\section{Working with a Partially Observed Graph}\label{sec:partial}

In this section we set up the framework in which the algorithm operates. We explain what it means to keep edges that have not arrived yet, how to trim such a set of edges to bounded degree, and how to express local functions on the trimmed graph as polynomials.

Until \cref{sec:unknown} we assume that the length of the stream is known. Also, we fix a number $r$ with $1\le r\le n$. The reader should think of $r$ as $\nu(G)$. All errors will be measured relative to $r$.

\subsection{Arrival times}

It is convenient to think of the stream as a process in continuous time. Give every edge $e$ an independent arrival time, uniform in $[0,1]$, and let the edges arrive in the order of their times. The resulting order is uniformly random. The algorithm does not see the times, but this is not a limitation, as we explain now.

The algorithm works along a \emph{schedule} $0=t_0<t_1<t_2<\dots<1$ of boundaries, which is fixed in advance. An interval $(t,t']$ between two boundaries has \emph{relative length} $q$ if $t'-t=q(1-t)$, so $q$ is the fraction of the remaining time that it occupies.

\begin{observation}\label{obs:fresh}
Fix a boundary $t$, and condition on everything that happened up to time $t$: on the edges that arrived and their arrival times, on all the coins that were tossed, and on the set of edges that have not arrived. Then the arrival times of the edges that have not arrived are independent and uniform in $(t,1]$. In particular, each of them arrives in the next interval of relative length $q$ with probability $q$, independently of the others.
\end{observation}
\begin{proof}
The times are independent of each other and of the coins. All we learn about an edge that has not arrived is that its time is larger than $t$, and a uniform variable in $[0,1]$ is uniform in $(t,1]$ under this condition.
\end{proof}

To follow the schedule, the algorithm has to know how many edges arrive in each interval. Suppose that $u$ edges have not arrived by time $t$. By \cref{obs:fresh}, the number of edges in the next interval of relative length $q$ has the distribution $\Bin(u,q)$. So the algorithm draws a number from $\Bin(u,q)$ and reads this many edges. The next edges of the stream are a uniformly random sequence of edges that have not arrived, so this has exactly the right distribution. All our relative lengths are powers of two. Hence $\Bin(u,q)$ can be sampled with fair coins and a counter of $O(\log n)$ bits. In the analysis we only condition on what happened before the boundary, and never on the number that is drawn for the next interval.

\subsection{The kept set}

The algorithm maintains a \emph{kept set} $K\subseteq G$. It starts empty and only grows. It grows by means of \emph{rules}. At a boundary $t$, the algorithm may fix a rule, which assigns a probability $p_e$ to every edge $e\notin K$ that has not arrived yet. From now on, whenever such an edge arrives, it is kept with probability $p_e$.

For the analysis, we toss the coins of a rule at the moment the rule is fixed, for all edges that have not arrived, at once. This does not change the distribution of anything. But it allows us to speak about $K$ as a well-defined set of edges at each boundary. Some of its edges have arrived, and these are stored in memory. The others are promised: they will be stored when they arrive, but at the moment the algorithm does not know them. This is the situation in \cref{fig:promised}.

When an edge arrives, the algorithm goes over the rules in the order in which they were fixed and tosses their coins. In this way it learns whether the edge belongs to $K$, and which rule selected it. There will be only a constant number of rules, so this information takes $O(1)$ bits per stored edge.

Note that $K$ is determined by the graph, the coins, and the arrivals before the boundary. So \cref{obs:fresh} applies to the edges of $K$ that have not arrived. This is what makes it possible to sample from $K$, even though $K$ is only partially known.

\begin{definition}[Sampling a kept set]
Let $q$ be a power of two with $q<1$. To \emph{sample $K$ at rate $q$}, wait for the next interval of relative length $q$. An edge of $K$ that has arrived before the interval is sampled with probability $q$, by tossing a coin. An edge of $K$ that has not arrived before the interval is sampled if and only if it arrives during the interval.
\end{definition}

By \cref{obs:fresh}, every edge of $K$ is sampled with probability $q$, and these events are independent. At the end of the interval, all sampled edges are stored, and the algorithm knows which ones they are.

\subsection{Trimming and surviving trees}

Our first use of sampling is to bring down the degrees.

\begin{definition}[Trimming]
Let $p<1$ be a power of two and let $d\ge1$ be an integer. The procedure \Trim$(K;p,d)$ does the following.
\begin{enumerate}
\item Sample $K$ at rate $p$, and let $X$ be the set of endpoints of the sampled edges. Delete the vertices in $X$, and denote the result by $K'$.
\item Delete from $K'$ all vertices $v$ with $d_{K'}(v)>d$, and denote the result by $\Ko$.
\end{enumerate}
\end{definition}

The graph $\Ko$ has maximum degree at most $d$. If we put
\[
Z=X\cup\{v:\ d_{K'}(v)>d\},
\]
then $\Ko$ consists of exactly those edges of $K$ that avoid $Z$. When $K$ has at most $Ar$ edges, the set $Z$ is small. The expected number of sampled edges is at most $pAr$, and $K'$ has at most $2Ar/d$ vertices of degree more than $d$. Therefore
\begin{equation}\label{eq:Z}
\E\abs Z\le\Bigl(2pA+\frac{2A}d\Bigr)r .
\end{equation}

The algorithm performs only the first step. It learns $X$, so it can tell for every arriving edge of $K$ whether it belongs to $K'$. But it does not learn the degrees in $K'$, since most of $K'$ has not arrived. So it does not know $\Ko$.

The graph $K'$ does not have bounded degree, but it is unlikely that a vertex of high degree is not isolated in $K'$: this requires that none of its edges was sampled. The next lemma expresses this in the form in which we need it. It considers all copies of a fixed tree in $K$ that survive the deletion of $X$. Every vertex of the copy may contribute a factor that grows with its degree. As long as this factor grows more slowly than $(1-p)^{-j/2}$, where $j$ is the degree, the expected sum of all contributions is linear in $r$.

\begin{lemma}[Surviving trees]\label{lem:trees}
Let $\abs K\le Ar$. Sample every edge of $K$ independently with probability $p\in(0,1)$, and let $X$ be the set of endpoints of the sampled edges. Let $T$ be a rooted tree, and for every $z\in V(T)$ let $f_z$ be a nonnegative function on the positive integers. Then
\[
\E\;\sum_{\phi}\;\prod_{z\in V(T)}\one[\phi(z)\notin X]\cdot f_z\bigl(d_K(\phi(z))\bigr)\;\le\;2Ar\prod_{z\in V(T)}S_z,
\qquad
S_z=\sup_{j\ge1}\;j^{\abs{V(T)}}(1-p)^{j/2}f_z(j).
\]
Here $\phi$ ranges over the injective maps $V(T)\to V$ that map edges of $T$ to edges of $K$ and whose image contains no isolated vertex of $K$.
\end{lemma}
\begin{proof}
Fix $\phi$. Its image avoids $X$ if and only if no edge that touches the image was sampled. The sum of the degrees of the vertices in the image counts every such edge at most twice. So at least $\frac12\sum_zd_K(\phi(z))$ edges touch the image, and
\[
\Pr[\phi(V(T))\cap X=\emptyset]\le(1-p)^{\frac12\sum_zd_K(\phi(z))}=\prod_z(1-p)^{d_K(\phi(z))/2}.
\]
Hence the expectation in the lemma is at most $\sum_\phi\prod_zF_z(d_K(\phi(z)))$, where $F_z(j)=(1-p)^{j/2}f_z(j)$. The summands are nonnegative, so we may drop the condition that $\phi$ is injective.

Now we sum over the images of the vertices of $T$, from the leaves up to the root. We claim the following. Fix $z$ and the image $\phi(z)=u$, and sum over all possible images of the vertices below $z$. Then the product of the factors $F$ over the subtree of $z$ sums up to at most the product of $S_{z'}$ over this subtree. To see this, let $j=d_K(u)\geq 1$ and suppose that $z$ has $c$ children. The image of each child is one of the $j$ neighbors of $u$. By induction, for each of these choices the subtree of the child contributes at most the product of its $S_{z'}$. So the children contribute at most $j^c$ times the product of $S_{z'}$ over all vertices below $z$. Since $c<\abs{V(T)}$, we have $F_z(j)\cdot j^c\le S_z$, and the claim follows.

Finally, the image of the root is one of the at most $2\abs K\le2Ar$ vertices that are not isolated in $K$.
\end{proof}

\subsection{Local rules}

We will make decisions about a vertex by looking at the graph around it. The following definition makes this precise. We consider \emph{labeled} graphs, in which every vertex and every edge carries a label from a finite alphabet of constant size. In our application, the labels of the vertices will contain a constant number of random bits. The labels of the edges will contain the information at which point the edge was selected to $K$.

The \emph{$R$-ball} of $v$ in $\Gamma$ is the subgraph of $\Gamma$ that is induced by the vertices at distance at most $R$ from $v$, with $v$ marked as the root. Two balls have the same \emph{type} if there is an isomorphism between them that preserves the root, the labels, and the relative order of the names of the vertices.

\begin{definition}[Local rule]
A \emph{local rule} $b$ of radius $R$ and degree $d$ assigns a value $b_v(\Gamma)\in\{0,1\}$ to every vertex $v$ of every labeled graph $\Gamma$ of maximum degree at most $d$. The value depends only on the type of the $R$-ball of $v$ in $\Gamma$. We require that $b_v(\Gamma)=1$ whenever $v$ is isolated in $\Gamma$.
\end{definition}

Since the degrees are bounded, there are only constantly many types. So a local rule is a finite table.

Let $b$ be a local rule of degree $d$, and consider the trimmed graph $\Ko$. We abbreviate $b_v=b_v(\Ko)$. The vertices with $b_v=1$ are called \emph{eligible}, and the set of eligible vertices is denoted by $F$. Of course we would like to know $F$. But $b_v$ depends on $\Ko$, which the algorithm does not know.

\subsection{Polynomial surrogates}

Our goal now is to replace $b_v$ by a polynomial of constant degree in the indicators of the edges of $K'$. The value of such a polynomial can be estimated from a sample of $K'$.

We write $\Yk(v;\Gamma)$ for the family that contains the empty set, and all nonempty sets $Y\subseteq\Gamma$ with at most $k$ edges that are connected and contain an edge at $v$. A \emph{polynomial of degree $k$} will be an expression of the form
\[
h_v=\sum_{Y\in\Yk(v;K')}\beta_v(Y),
\]
where the coefficient $\beta_v(Y)$ depends only on the type of the labeled graph $Y$ with root $v$.

The first step is to replace the threshold function $\one[j\le d]$ by a polynomial. Certainly this cannot be done with a small error for all $j$ simultaneously. However, we can afford an error that grows exponentially with $j$, as long as the rate $\zeta$ of the exponential is small. This is where the Chebyshev polynomials enter.

\begin{lemma}[A polynomial threshold]\label{lem:cut}
For every integer $d\ge1$ and all rational $\zeta,\xi\in(0,1]$ there is a polynomial $\cut$ with rational coefficients, such that $\cut(0)=1$ and
\[
\bigabs{\cut(j)-\one[j\le d]}\le\xi e^{\zeta j}\qquad\text{for all integers }j\ge0.
\]
The coefficients of $\cut$ can be computed from $d,\zeta,\xi$.
\end{lemma}
\begin{proof}
We first approximate the function $\one[i=0]$. Let $a\ge8/\zeta$ be an integer, let $m$ be a large integer with $am\ge2$, and define
\[
Q(i)=\frac{T_m\bigl(1-\frac{2(i-1)}{am}\bigr)}{T_m\bigl(1+\frac2{am}\bigr)}.
\]
Then $Q(0)=1$. We claim that
\begin{equation}\label{eq:Q}
\abs{Q(i)}\le2e^{-\sqrt{2m/a}}\cdot e^{\zeta i/2}\qquad\text{for all integers }i\ge1.
\end{equation}
By \cref{fact:cheb}(c) with $u=\frac2{am}$, the denominator is at least $\frac12e^{m\sqrt{2/(am)}}=\frac12e^{\sqrt{2m/a}}$. So it is enough to bound the numerator by $e^{\zeta i/2}$. If $1\le i\le1+am$, then the argument of $T_m$ in the numerator lies in $[-1,1]$, and the numerator is at most $1$ in absolute value. Otherwise $i=1+\lambda am$ for some $\lambda>1$, and the argument is $1-2\lambda$. By \cref{fact:cheb}(b), the numerator is at most $(2(2\lambda-1))^m\le(4\lambda)^m$. On the other hand, $\zeta i/2\ge\zeta\lambda am/2\ge4\lambda m$. Since $4\lambda\le e^{4\lambda}$, the numerator is at most $e^{4\lambda m}\le e^{\zeta i/2}$. This proves \eqref{eq:Q}.

Now let
\[
\cut(j)=\sum_{l=0}^d\binom jl\,Q(j-l).
\]
This is a polynomial in $j$. Fix an integer $j\ge0$. The terms with $l>j$ vanish. The term with $l=j$ appears if and only if $j\le d$, and its value is $Q(0)=1$. So $\cut(j)-\one[j\le d]$ is the sum of the terms with $l\le d$ and $l<j$. For $j=0$ there are no such terms, and $\cut(0)=1$. For $j\ge1$ there are at most $d+1$ of them, and by \eqref{eq:Q} each one is at most $j^d\cdot2e^{-\sqrt{2m/a}}e^{\zeta j/2}$. Altogether,
\[
\bigabs{\cut(j)-\one[j\le d]}\le2(d+1)\,e^{-\sqrt{2m/a}}\cdot j^de^{-\zeta j/2}\cdot e^{\zeta j}.
\]
The function $j^de^{-\zeta j/2}$ is bounded, and $a$ does not depend on $m$. So for $m$ large enough, the right-hand side is at most $\xi e^{\zeta j}$.
\end{proof}

We can now state the main result of this section. The polynomial $h_v$ that it provides is called the \emph{surrogate} of $b_v$.

\begin{lemma}[Surrogates for local rules]\label{lem:surrogate}
Let $\abs K\le Ar$, let $K'$ and $\Ko$ be the graphs produced by \Trim$(K;p,d)$, and let $b$ be a local rule of radius $R$ and degree $d$. For every $\xi\in(0,1]$ there is a constant $k$, and there are rational coefficients $\beta_v(Y)$ with $\beta_v(\emptyset)=1$, such that the polynomials
\[
h_v=\sum_{Y\in\Yk(v;K')}\beta_v(Y)
\]
have the following properties.
\begin{enumerate}[label=(\roman*)]
\item $h_v\ge0$ for every $v$.
\item If $v$ is isolated in $K'$, then $h_v=b_v=1$.
\item $\E\sum_v(h_v-b_v)^2\le C_1\xi^2r$, where $C_1$ depends on $A,p,d,R$ but not on $\xi$.
\end{enumerate}
The coefficient $\beta_v(Y)$ depends only on the type of $Y$ with root $v$. In particular, there are only constantly many different coefficients.
\end{lemma}

The independence of $C_1$ from $\xi$ is important, since it allows us to make the total error as small as we like. Property (i) may look like a technicality, but it will play a role. It implies that the surrogate number of eligible neighbors can only decrease when neighbors are removed.

\begin{proof}
The proof has three steps.

\smallskip
\noindent\emph{Step 1: writing $b_v$ as a sum over small connected sets.}
Let $b_v(Y)$ denote the value of the rule on the graph with edge set $Y\subseteq\Ko$, where vertices and edges keep their labels. By M\"obius inversion over the subsets of $\Ko$,
\[
b_v(\Ko)=\sum_{Y\subseteq\Ko}m_v(Y),\qquad\text{where}\quad m_v(Y)=\sum_{Y'\subseteq Y}(-1)^{\abs{Y\setminus Y'}}\,b_v(Y').
\]
Most of these terms vanish. Suppose that $Y$ contains an edge $e$ that does not lie in the $R$-ball of $v$ in $Y$. Let $Y'\subseteq Y\setminus\{e\}$. Distances can only increase when edges are removed, so $e$ does not lie in the $R$-ball of $v$ in $Y'\cup\{e\}$ either. So at least one endpoint of $e$ is at distance more than $R$ from $v$ in $Y'\cup\{e\}$, and $e$ cannot lie on a path of length at most $R$ that starts at $v$. Hence $Y'$ and $Y'\cup\{e\}$ have the same $R$-ball around $v$, and $b_v(Y')=b_v(Y'\cup\{e\})$. In the sum that defines $m_v(Y)$ these two terms cancel, and we get $m_v(Y)=0$.

So we only need to consider the empty set, and sets $Y$ in which every edge belongs to the $R$-ball of $v$. Such sets are connected and contain an edge at $v$. Since $\Ko$ has maximum degree at most $d$, they have at most $k_0=(d+1)^{R+1}$ edges. Also, $m_v(\emptyset)=1$, since isolated vertices are eligible.

Next we express the condition $Y\subseteq\Ko$ in terms of $K'$. A set $Y\subseteq K'$ is contained in $\Ko$ if and only if $d_{K'}(z)\le d$ for every vertex $z\in V(Y)$, where $V(Y)$ is the set of endpoints of edges of $Y$. Therefore
\begin{equation}\label{eq:mobius}
b_v=1+\sum_Ym_v(Y)\prod_{z\in V(Y)}\one[d_{K'}(z)\le d],
\end{equation}
where $Y$ ranges over the nonempty sets in $\mathcal Y_{k_0}(v;K')$ with maximum degree at most $d$. Note that $\abs{m_v(Y)}\le2^{k_0}$.

\smallskip
\noindent\emph{Step 2: the surrogate.}
Let $\zeta=p/16$, and let $\cut$ be the polynomial from \cref{lem:cut} for $d$, $\zeta$ and $\xi$. Define
\[
\widetilde h_v=1+\sum_Ym_v(Y)\prod_{z\in V(Y)}\cut(d_{K'}(z)),
\qquad h_v=\widetilde h_v^{\,2},
\]
where $Y$ ranges over the same sets as before. Clearly $h_v\ge0$. If $v$ is isolated in $K'$, then the sums are empty and $h_v=b_v=1$.

Let us check that $h_v$ is a polynomial in the sense defined above. Write $\cut$ in the binomial basis, $\cut(j)=\sum_lc_l\binom jl$. The number $\binom{d_{K'}(z)}l$ counts the sets of $l$ edges of $K'$ at $z$. So if we expand the product over $z\in V(Y)$, we get a sum over all ways to choose, for every $z\in V(Y)$, a set $E_z$ of at most $\deg(\cut)$ edges of $K'$ at $z$. The coefficient is $\prod_zc_{\abs{E_z}}$. The union of $Y$ with all the sets $E_z$ is connected and contains an edge at $v$, and its size is bounded by a constant. Collecting the terms with the same union, we see that $\widetilde h_v$ is a polynomial. The product of two such expressions is again of this form, since the union of two connected sets that both touch $v$ is connected and touches $v$. Thus $h_v=\widetilde h_v^{\,2}$ is a polynomial of some constant degree $k$. Its coefficients are rational, and they depend only on types.

\smallskip
\noindent\emph{Step 3: the error.}
By \cref{lem:cut}, $\abs{\cut(j)}\le1+\xi e^{\zeta j}\le2e^{\zeta j}$. Replace the indicators in a product by values of $\cut$, one factor at a time. Each replacement changes one factor by at most $\xi e^{\zeta d_{K'}(z)}$, and the other factors are at most $2e^{\zeta d_{K'}(\cdot)}$. Since $d_{K'}\le d_K$, we obtain
\[
\bigabs{\widetilde h_v-b_v}\le C\xi\sum_Y\prod_{z\in V(Y)}2e^{\zeta d_K(z)},
\qquad
\bigabs{\widetilde h_v+b_v}\le C\Bigl(1+\sum_Y\prod_{z\in V(Y)}2e^{\zeta d_K(z)}\Bigr),
\]
where $C$ depends only on $d$ and $R$. Since $b_v\in\{0,1\}$, we have $b_v=b_v^2$, and hence
\[
(h_v-b_v)^2=(\widetilde h_v^{\,2}-b_v^2)^2=(\widetilde h_v-b_v)^2\,(\widetilde h_v+b_v)^2 .
\]
Insert the two bounds and expand. We get $C\xi^2$ times a sum over tuples of at most four sets $Y$, at least one of them nonempty. The union of the sets in a tuple is a connected subset of $K'$ that touches $v$, and it has at most $4k_0+1$ vertices. A vertex $z$ of the union appears in at most four of the sets, so it contributes at most $(2e^{\zeta d_K(z)})^4\le16e^{4\zeta d_K(z)}\le 16e^{pd_K(z)/4}$.

Choose a spanning tree of the union and root it at $v$. We view it as an embedding $\phi$ of a tree $T$ with at most $4k_0+1$ vertices. All its vertices have an edge in $K'$, so none of them is in $X$. Every embedded tree is obtained from a bounded number of tuples, because the tuple consists of sets of edges between at most $4k_0+1$ given vertices. Therefore
\[
\E\sum_v(h_v-b_v)^2\le C\xi^2\sum_T\E\sum_\phi\prod_{z\in V(T)}\one[\phi(z)\notin X]\cdot16\,e^{pd_K(\phi(z))/4},
\]
where $T$ ranges over the rooted trees with at most $4k_0+1$ vertices. Apply \cref{lem:trees} with $f_z(j)=16e^{pj/4}$. Since $(1-p)^{j/2}\le e^{-pj/2}$,
\[
S_z\le\sup_{j\ge1}16\,j^{\abs{V(T)}}e^{-pj/4}<\infty,
\]
and this bound does not depend on $\xi$. There are finitely many trees $T$, and (iii) follows.
\end{proof}

The surrogate $h_v$ is a real number. We would like to compare it with a set of vertices. We call an eligible vertex \emph{certified} if its surrogate is not much smaller than $1$, and we put
\begin{equation}\label{eq:certified}
S=\{v\in F:\ h_v\ge\tfrac12\},\qquad U=V\setminus S,\qquad \err_v=\bigabs{h_v-\one_S(v)} .
\end{equation}
The next corollary says that we lose almost nothing if we work with certified vertices instead of eligible ones.

\begin{corollary}\label{cor:certified}
In the setting of \cref{lem:surrogate}:
\begin{enumerate}[label=(\roman*)]
\item $\one_S(v)\le2h_v$ and $\err_v\le3\abs{h_v-b_v}$ for every $v$.
\item If $v$ is isolated in $K'$, then $v\in S$ and $\err_v=0$. In particular $\abs U\le2Ar$.
\item $\E\sum_v\err_v\le C_2\xi r$, $\;\E\abs{F\setminus S}\le C_2\xi r$ and $\;\E\sum_v\err_v^2\le C_2\xi^2r$, where $C_2$ does not depend on $\xi$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first inequality in (i) is clear. If $v\in F\setminus S$, then $b_v=1$ and $h_v<\frac12$, so $\abs{h_v-b_v}>\frac12$. Hence $\abs{b_v-\one_S(v)}\le2\abs{h_v-b_v}$ in all cases, and $\err_v\le\abs{h_v-b_v}+\abs{b_v-\one_S(v)}\le3\abs{h_v-b_v}$. This also shows that $\abs{F\setminus S}\le2\sum_v\abs{h_v-b_v}$.

Part (ii) follows from \cref{lem:surrogate}(ii). The bound on $\abs U$ holds because at most $2\abs K$ vertices are not isolated.

For (iii), the last bound follows from (i) and \cref{lem:surrogate}(iii). For the first two, recall that $h_v=b_v$ unless $v$ is one of the at most $2Ar$ vertices that are not isolated in $K$. By the Cauchy--Schwarz and Jensen inequalities,
\[
\E\sum_v\abs{h_v-b_v}\le\sqrt{2Ar}\cdot\E\Bigl(\sum_v(h_v-b_v)^2\Bigr)^{1/2}\le\sqrt{2Ar}\cdot\sqrt{C_1\xi^2r}=\sqrt{2AC_1}\;\xi r.\qedhere
\]
\end{proof}

\section{The Sampling Lemma}\label{sec:sampling}

This section contains the heart of the proof. We have a kept set $K$, a local rule that declares some vertices to be eligible, and a set $J$ of future edges. We want to keep a small number of edges from $J$ that contain a large matching between eligible vertices, without knowing which vertices are eligible.

\begin{lemma}[Sampling lemma]\label{lem:sampling}
Let $A,d,R,N$ be positive integers, let $p<1$ be a power of two, and let $\gamma\in(0,\frac1{16}]$, $\omega\in(0,1)$ and $\alpha\in(0,\frac14)$. There are an integer $A'$ and a constant $r_0$, and there is a procedure \Select{}, such that the following holds whenever $r\ge r_0$.

\smallskip\noindent
\textbf{Setting.} At some boundary the kept set $K$ satisfies $\abs K\le Ar$. The algorithm performs \Trim$(K;p,d)$, which ends at a boundary $t_1$. Let $b^1,\dots,b^N$ be local rules of radius $R$ and degree $d$ that were fixed before the trimming, and let $F^j$ be the set of vertices that are eligible for $b^j$ in $\Ko$. Let $J$ be a set of edges that is disjoint from $K$, such that no edge of $J$ has arrived by time $t_1$ and $\nu(J)\le r$. The set $J$ is determined at time $t_1$, and the algorithm is able to tell whether an arriving edge belongs to $J$.

\smallskip\noindent
\textbf{Guarantee.} Starting at time $t_1$, \Select{} uses at most an $\alpha$ fraction of the remaining time. Then it fixes $N$ rules. The $j$-th rule selects a random subset $\Jhat^j$ of the edges of $J$ that arrive later. For every $j$, with probability at least $1-\omega$,
\[
\abs{\Jhat^j}\le A'r\qquad\text{and}\qquad\nu\bigl(\Jhat^j[F^j]\bigr)\ge\frac{\nu(J[F^j])}{33}-3\gamma r .
\]
\end{lemma}

The factor $33$ is harmless. In \cref{sec:known} we will only need that the selected edges contain a constant fraction of what is available. The important point is that the factor is an absolute constant, and that the additive error $\gamma$ is under our control.

\subsection{The procedure}

The procedure treats the $N$ rules in parallel. It uses the same intervals for all of them, and separate registers. So we fix one of the rules and omit the index $j$. We write $F$ for its eligible set and $h_v$ for its surrogate.

We start by choosing the constants, in this order.
\begin{itemize}
\item $\theta=1/t$, where $t\ge16$ is an integer with $\theta\le\gamma$. Consecutive scales will differ by a factor of $1+\theta$.
\item $A_0$, an integer with $A_0\ge\max\bigl\{\frac{20}\theta,\frac{8(5A+1)}{\gamma\theta}\bigr\}$.
\item $\xi$, the accuracy of the surrogate. It is small compared to $\gamma,\omega,A$, and it will be chosen in \cref{lem:good}. This determines the degree $k$ of the surrogate, by \cref{lem:surrogate}.
\item $\varphi=\frac1{100(k+1)}$. This exponent determines the sampling rates.
\item $D_*$, the last scale. It is large compared to all previous constants.
\end{itemize}
When there are $N$ rules, we choose $\xi$, $k$ and $D_*$ such that they are suitable for all of them.

The scales are $D_0=2A_0n$ and $D_{i+1}=\frac{D_i}{1+\theta}$. We stop at the first index $s$ with $D_s\le D_*$. So $s=O(\log n)$, and $D_i>D_*$ for all $i<s$. At scale $D_i$ we use the weight and the sampling rate
\[
a_i=\frac{\theta A_0}{D_i},\qquad q_i\in\bigl(\tfrac12D_i^{-\varphi},D_i^{-\varphi}\bigr],\quad q_i\text{ a power of two}.
\]
We will often use that the scales form a geometric progression. For every $a>0$,
\begin{equation}\label{eq:geom}
\sum_{i<s}D_i^{-a}\le\frac{D_*^{-a}}{1-(1+\theta)^{-a}},
\end{equation}
since the largest term is $D_{s-1}^{-a}<D_*^{-a}$. So by choosing $D_*$ large we can make all such sums as small as we like. For the same reason,
\begin{equation}\label{eq:asum}
a_i=a_0+\theta\sum_{j<i}a_j\qquad\text{and}\qquad\sum_{j\le i}a_j\le\frac{2A_0}{D_i}.
\end{equation}
Indeed, $\sum_{j<i}a_j=\theta A_0\sum_{j<i}\frac{(1+\theta)^j}{D_0}=\frac{A_0}{D_i}-\frac{A_0}{D_0}$. Multiplying by $\theta$ gives the first equation, and using $i+1$ instead of $i$ gives $\sum_{j\le i}a_j\le\frac{A_0}{D_{i+1}}=\frac{(1+\theta)A_0}{D_i}$.

\begin{algobox}{The procedure Select, for one local rule}
All vertices start as active, $T_0=V$. For $i=0,1,\dots,s-1$:
\begin{enumerate}
\item \emph{Look at $K$.} In the next interval, of relative length $q_i$, sample $K'$ at rate $q_i$. Let $K'_i$ be the set of sampled edges. For every vertex $w$ compute
\[
\hhat_i(w)=\sum_{Y\in\Yk(w;K'_i)}q_i^{-\abs Y}\beta_w(Y).
\]
\item \emph{Look at $J$.} Consider the next interval, of relative length $q_i$. For every edge $vw\in J$ that arrives in this interval and has $v,w\in T_i$, add $q_i^{-1}\hhat_i(w)$ to a register $\ghat_i(v)$, add $q_i^{-1}\hhat_i(v)$ to $\ghat_i(w)$, and count one sampled edge at $v$ and one at $w$. The registers start at $0$.
\item \emph{Retire vertices.} A vertex $v\in T_i$ retires \emph{by load} if $\sum_{j\le i}a_j\,\ghat_j(v)\ge1$. Otherwise, it retires \emph{by degree} if it has more than $\frac12q_iD_i$ sampled edges in this stage. The vertices of $T_i$ that do not retire form $T_{i+1}$.
\end{enumerate}
\emph{The rule.} Let $T=T_s$. For an edge $e=uv$ put $x_e=\sum_{i<s:\,u,v\in T_i}a_i$. An edge $e\in J$ that arrives from now on is selected with probability $p_e=1$ if $u,v\in T$, and with probability $p_e=\min\{1,x_e\}$ otherwise, where $p_e$ is rounded up to a multiple of $2^{-\ceil{2\log n}}$.
\end{algobox}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=1cm]
 \draw[ink,line width=0.9pt,-{Stealth[length=6pt]}] (0,0)--(15.6,0);
 \def\bx#1#2#3#4{\fill[#3] (#1,0) rectangle (#2,0.62); \draw[ink!60,line width=0.4pt] (#1,0) rectangle (#2,0.62); \node[ink] at ({(#1+#2)/2},0.31) {\scriptsize #4};}
 \bx{0}{1.5}{ink!16}{\Trim{}}
 \bx{1.5}{2.1}{cool!30}{$K$}\bx{2.1}{2.7}{accent!30}{$J$}
 \bx{2.7}{3.45}{cool!30}{$K$}\bx{3.45}{4.2}{accent!30}{$J$}
 \bx{4.2}{5.15}{cool!30}{$K$}\bx{5.15}{6.1}{accent!30}{$J$}
 \node[ink] at (6.6,0.31) {$\cdots$};
 \bx{7.1}{8.5}{cool!30}{$K$}\bx{8.5}{9.9}{accent!30}{$J$}
 \bx{9.9}{15.1}{wash}{rule fixed, select from $J$}
 \foreach \x/\l in {1.5/$t_1$}{\draw[ink] (\x,-0.1)--(\x,0); \node[below,ink] at (\x,-0.08) {\small \l};}
 \foreach \x/\y/\l in {1.5/2.7/$D_0$,2.7/4.2/$D_1$,4.2/6.1/$D_2$,7.1/9.9/$D_{s-1}$}{
   \draw[decorate,decoration={brace,amplitude=3pt},ink] (\x+0.04,0.72)--(\y-0.04,0.72) node[midway,above=3pt] {\small \l};}
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},ink] (1.6,-0.48)--(9.85,-0.48) node[midway,below=4pt] {\small at most an $\alpha$ fraction of the remaining time (not to scale)};
\end{tikzpicture}
\caption{The schedule of one application of the sampling lemma. At scale $D_i$ we first look at a sample of $K$, to learn about eligibility, and then at a sample of $J$, to learn about degrees. The intervals get longer as the scale decreases.}
\label{fig:schedule}
\end{figure}

\Cref{fig:schedule} shows the schedule. The $i$-th stage takes a fraction of at most $2q_i\le2D_i^{-\varphi}$ of the remaining time. By \eqref{eq:geom}, we can choose $D_*$ such that all stages together use at most an $\alpha_0$ fraction of the time that remains at $t_1$, where
\begin{equation}\label{eq:alpha}
\alpha_0=\min\Bigl\{\alpha,\frac{\omega\gamma}{240}\Bigr\}.
\end{equation}

Before we start with the analysis, let us explain what the procedure tries to do. The active sets are nested, $T_0\supseteq T_1\supseteq\dots\supseteq T_s$. So $x_e$ depends only on the last stage in which both endpoints of $e$ were active, and the rule is described by one number in $\{0,\dots,s\}$ for each vertex. The weights $x_e$ are meant to be a fractional matching between eligible vertices, up to a constant factor. A vertex retires by load once the edges to its eligible neighbors have total weight about $1$. Of course the procedure does not know this weight, and uses the estimates $\ghat_i(v)$ instead.

The second way to retire deals with a different problem. A vertex may have many neighbors, almost none of which are eligible. Its load stays small, so it does not retire by load. But if it remained active until the end, then we would have to keep all its edges to other active vertices, and this may be too much. So we let it retire once we notice that it has more than about $D_i/2$ active neighbors. The danger is that we lose eligible vertices in this way. We will see that this rarely happens. An eligible vertex that retires by degree has many neighbors that are not certified, and there cannot be many such vertices, because there are at most $2Ar$ uncertified vertices, and each of them has a bounded load.

\subsection{Notation, and what we need from the trimming}

Let $S$, $U$ and $\err_v$ be as in \eqref{eq:certified}. Every vertex gets the \emph{weight} $\wt(v)=1+\err_v$, and $\wt(B)=\sum_{v\in B}\wt(v)$ for a set $B$. Let $Z_J$ be a vertex cover of $J$ with $\abs{Z_J}\le2\nu(J)\le2r$, which exists by \cref{fact:cover}. It is only used in the analysis.

For $i<s$ let $J_i$ be the set of edges of $J[T_i]$ that have not arrived before the second interval of stage $i$. Let $J_s$ be the set of edges of $J[T_s]$ that have not arrived by the end of the last stage. For $v\in T_i$, let $N_i(v)$ and $\deg_i(v)=\abs{N_i(v)}$ be the set of neighbors and the degree of $v$ in $J_i$. All of these can only shrink when $i$ grows. Define
\[
g_i(v)=\sum_{w\in N_i(v)}h_w .
\]
This is the quantity that the register $\ghat_i(v)$ is meant to estimate. For the analysis of the matching we compare three types of loads:
\begin{equation}\label{eq:loads}
L_v=\sum_{i<s:\,v\in T_i}a_i\,g_i(v),\qquad\quad
\LS_v=\sum_{i<s:\,v\in T_i}a_i\,\abs{N_i(v)\cap S},\qquad\quad
\Llate_v=\sum_{e}x_e .
\end{equation}
In the last sum, $e$ ranges over the edges $vw\in J$ with $w\in S$ that arrive after \Select{} has finished. The \emph{surrogate load} $L_v$ is what the procedure tries to control. The \emph{true load} $\LS_v$ counts certified neighbors. The \emph{late load} $\Llate_v$ only counts edges that can still be selected.

Finally, let $W_i$ be the set of vertices that are within distance $k$ in $K'$ from a vertex $u$ with $d_{K'}(u)>D_i^\varphi$. These are the vertices with a crowded neighborhood. Their estimates $\hhat_i$ may be far too noisy.

The following lemma collects everything that we need from the trimming.

\begin{lemma}\label{lem:good}
If $\xi$ is small enough and $D_*$ is large enough, then with probability at least $1-\frac\omega{10}$ over the trimming, the following event $\good$ holds:
\begin{enumerate}[label=(G\arabic*)]
\item $\sum_v\err_v\le\frac{\gamma r}{10}$, $\;\abs{F\setminus S}\le\frac{\gamma r}{10}$, and $\;\sum_v\err_v^2\le r$.
\item $\abs{W_i}\le rD_i^{-19}$ for all $i<s$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \cref{cor:certified}(iii), the expectations of the three quantities in (G1) are at most $C_2\xi r$, $C_2\xi r$ and $C_2\xi^2r$, where $C_2$ does not depend on $\xi$. So by Markov's inequality, if $\xi$ is small enough, then (G1) fails with probability at most $\frac\omega{20}$.

For (G2), let $v\in W_i$. Then $v$ is not isolated in $K'$, and it is the first vertex of a path of length at most $k$ in $K'$ whose last vertex $u$ satisfies $d_K(u)\ge d_{K'}(u)>D_i^\varphi$. This path avoids $X$. For each length at most $k$, apply \cref{lem:trees} where $T$ is the path, rooted at its first vertex. Use the function $f(j)=\bigl(jD_i^{-\varphi}\bigr)^{40/\varphi}=j^{40/\varphi}D_i^{-40}$ for the last vertex, and the constant function $1$ for all others. Since $f(d_K(u))\ge1$, the sum in \cref{lem:trees} is at least the number of such vertices $v$. Therefore
\[
\E\abs{W_i}\le CrD_i^{-40},
\]
where $C$ depends on $A$, $p$, $k$ and $\varphi$, but not on $i$. By \eqref{eq:geom}, $\E\sum_{i<s}\abs{W_i}D_i^{19}\le Cr\sum_{i<s}D_i^{-21}\le\frac{\omega r}{20}$ if $D_*$ is large enough. By Markov's inequality, with probability at least $1-\frac\omega{20}$ the sum is at most $r$, and then (G2) holds.
\end{proof}

The trimming is over at time $t_1$. At this point $K'$, $\Ko$, $F$, $S$, the surrogates $h_v$, the weights $\wt(v)$ and the sets $W_i$ are all determined. From now on we condition on everything that happened up to time $t_1$, and we assume that $\good$ holds. We write $\Pone$ and $\Eone$ for probabilities and expectations under this condition. Below we will define several exceptional events. We bound the probability of each of them under $\Pone$, and we never condition on them when we compute an expectation.

\subsection{Degrees stay below the scale}

At scale $D_i$ an active vertex should have at most about $D_i$ active neighbors, since otherwise it would have retired by degree. There are exceptions, and we show that they are negligible. Let
\[
\Xi_i=\sum_{v\in T_i:\,\deg_i(v)>D_i}\wt(v)\deg_i(v).
\]

\begin{lemma}\label{lem:excess}
For all $i\le s$ and $y>0$,
\begin{equation}\label{eq:many}
\sum_{v\in T_i:\,\deg_i(v)\ge y}\wt(v)\le\frac{4rD_i+2\,\Xi_i}y+r .
\end{equation}
Moreover, $\Eone[\Xi_i]\le rD_i^{-12}$ for all $i\le s$.
\end{lemma}
\begin{proof}
The set $Z_J$ covers $J_i$. A vertex of $Z_J\cap T_i$ with degree at most $D_i$ covers at most $D_i$ edges of $J_i$, and the other vertices of $Z_J \cap T_i$ cover at most $\Xi_i$ edges together. So
\begin{equation}\label{eq:Jsize}
\abs{J_i}\le2rD_i+\Xi_i .
\end{equation}
At most $2\abs{J_i}/y$ vertices have degree at least $y$ in $J_i$. Their total weight is at most $2\abs{J_i}/y+\sum_v\err_v$, and the last sum is at most $r$ by (G1). This proves \eqref{eq:many}.

We prove the second part by induction on $i$. We have $\Xi_0=0$, because $D_0>n$. Now consider stage $i<s$, and condition on everything up to the beginning of its second interval. At this point $T_i$ and $J_i$ are determined. By \cref{obs:fresh}, every edge of $J_i$ arrives in this interval with probability $q_i$, independently. Let $v\in T_i$ be a vertex with $j=\deg_i(v)>D_{i+1}$. Since $\theta\le\frac1{16}$, we have $j>\frac{16}{17}D_i$. If $v$ does not retire, then it has at most $\frac12q_iD_i<\frac{17}{32}q_ij$ sampled edges, while the expected number is $q_ij$. By \cref{thm:chernoff}(a) with $a=\frac{15}{32}$, the probability of this is at most $e^{-q_ij/10}$.

If $v$ does retire, it does not contribute to $\Xi_{i+1}$. Since $\deg_{i+1}(v)\le\deg_i(v)$, the expected contribution of $v$ to $\Xi_{i+1}$ is at most $\wt(v)\cdot je^{-q_ij/10}$. The function $je^{-q_ij/10}$ is decreasing for $j\ge10/q_i$. Since $10/q_i\le20D_i^\varphi$ is smaller than $\frac{16}{17}D_i$ when $D_*$ is large,
\[
je^{-q_ij/10}\le D_i\exp\Bigl(-\tfrac1{10}\cdot\tfrac12D_i^{-\varphi}\cdot\tfrac{16}{17}D_i\Bigr)\le e^{-\sqrt{D_i}} ,
\]
again for $D_*$ large. We sum over all $v$ with $\deg_i(v)>D_{i+1}$ and use \eqref{eq:many} with $y=D_{i+1}\ge\frac{16}{17}D_i$. The conditional expectation of $\Xi_{i+1}$ is at most
\[
e^{-\sqrt{D_i}}\Bigl(\frac{4rD_i+2\,\Xi_i}{D_{i+1}}+r\Bigr)\le e^{-\sqrt{D_i}}(6r+3\,\Xi_i).
\]
Taking expectations and using the induction hypothesis, $\Eone[\Xi_{i+1}]\le9re^{-\sqrt{D_i}}\le rD_i^{-12}\le rD_{i+1}^{-12}$.
\end{proof}

\subsection{Estimates are accurate, except at a few vertices}

We now show that the registers $\ghat_i(v)$ are good estimates for $g_i(v)$, except at a small number of vertices, which we call exceptional.

\begin{definition}\label{def:exceptional}
For $i<s$, a vertex $v\in T_i$ belongs to the set $B_i$ if at least one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item $\deg_i(v)>D_i$.
\item $\deg_i(v)\le D_i$, and $N_i(v)$ contains a vertex of $W_i$.
\item Neither (a) nor (b) holds, and $\abs{a_i\ghat_i(v)-a_ig_i(v)}>D_i^{-\varphi}$.
\item $\deg_i(v)<\frac14D_i$, but $v$ has more than $\frac12q_iD_i$ sampled edges in stage $i$.
\end{enumerate}
The vertices in $B=\bigcup_{i<s}B_i$ are called \emph{exceptional}. All other vertices are \emph{ordinary}.
\end{definition}

\begin{lemma}[Few exceptional vertices]\label{lem:exceptional}
$\Eone[\wt(B_i)]\le rD_i^{-4}$ for every $i<s$.
\end{lemma}
\begin{proof}
We write $D=D_i$ and $q=q_i$, and consider the four cases separately. In each case we show that the expected weight is much smaller than $rD^{-4}$ when $D_*$, and hence $D$, is large enough.

\emph{Case (a).} The weight of these vertices is at most $\Xi_i/D$, and its expectation is at most $rD^{-13}$ by \cref{lem:excess}.

\emph{Case (b).} Let $\lambda r$ be the number of these vertices. Each of them has a neighbor in $W_i$. So by (G2)
\[
\lambda r\le\sum_{w\in W_i\cap T_i}\deg_i(w)\le D\abs{W_i}+\Xi_i\le rD^{-18}+\Xi_i,
\]
and $\Eone \lambda\le2D^{-12}$. By the Cauchy--Schwarz inequality and (G1), the sum of $\err_v$ over a set of $\lambda r$ vertices is at most $\sqrt{\lambda r}\cdot\sqrt r=\sqrt\lambda\,r$. So the total weight is at most $(\lambda+\sqrt\lambda)r$. Its expectation is at most $(2D^{-12}+\sqrt{2D^{-12}})r\le4D^{-6}r$, since $\Eone \sqrt\lambda\le\sqrt{\Eone \lambda}$.

\emph{Case (d).} Condition on everything up to the beginning of the second interval of stage $i$. The number of sampled edges at $v$ has the distribution $\Bin(\deg_i(v),q)$, and its expectation is less than $\frac14qD$. By \cref{thm:chernoff}(b) with $\lambda=\frac14qD$, the probability that there are more than $\frac12qD$ sampled edges is at most $e^{-qD/12}$. This also requires $\deg_i(v)>\frac12qD$. We apply \eqref{eq:many} with $y=\frac12qD$. Together with $\Eone \Xi_i\le r$, the expected weight is at most $e^{-qD/12}\bigl(\frac{8rD+4r}{qD}+r\bigr)$. Since $qD\ge\frac12D^{1-\varphi}$, this is tiny.

\emph{Case (c).} This is the main case. Here we use that the estimates of many neighbors average out. Condition on everything up to the beginning of stage $i$, and also on which edges of $J$ arrive in its first interval. This determines $T_i$, $J_i$ and the sets $N_i(v)$. The sample $K'_i$ is not affected by this condition, because $K'$ and $J$ are disjoint. So by \cref{obs:fresh}, every edge of $K'$ belongs to $K'_i$ with probability $q$, every edge of $J_i$ arrives in the second interval with probability $q$, and all these events are independent.

Let $v\in T_i$ be a vertex for which neither (a) nor (b) holds. We have
\[
\ghat_i(v)=\sum_{w\in N_i(v)}\one[vw\text{ arrives in the second interval}]\cdot q^{-1}\,\hhat_i(w).
\]
A set $Y\subseteq K'$ is contained in $K'_i$ with probability $q^{\abs Y}$, so $\E[\hhat_i(w)]=\sum_{Y\in\Yk(w;K')}\beta_w(Y)=h_w$. By independence, $\E[\ghat_i(v)]=g_i(v)$. It remains to bound the deviation from the expectation.

Let $w\in N_i(v)$. Since (b) does not hold, $w\notin W_i$. So all vertices within distance $k$ from $w$ in $K'$ have degree at most $D^\varphi$ in $K'$. This has the following consequences.
\begin{itemize}
\item The family $\Yk(w;K')$ contains at most $CD^{\varphi k}$ sets. Indeed, every set in it can be built by adding edges one by one, starting at $w$, such that each new edge touches a vertex that was reached before. In each step there are at most $(k+1)D^\varphi$ possibilities.
\item Consequently, $\abs{h_w}$ and $\abs{\hhat_i(w)}$ are at most $CD^{\varphi k}q^{-k}\le CD^{2\varphi k}$.
\item At most $CD^{\varphi(k+1)}$ edges of $K'$ belong to sets in $\Yk(w;K')$.
\item Let $e$ be an edge of $K'$. Consider the vertices $w\in N_i(v)$ for which $e$ belongs to a set in $\Yk(w;K')$. Each of them can be reached from an endpoint of $e$ by a path of length at most $k$, in which all vertices have degree at most $D^\varphi$. So there are at most $CD^{\varphi k}$ of them.
\end{itemize}

Suppose first that $\deg_i(v)<\sqrt D$. Then the deviation is small for trivial reasons. Each of the fewer than $\sqrt D$ summands of $\ghat_i(v)$ and of $g_i(v)$ is at most $q^{-1}\cdot CD^{2\varphi k}\le CD^{2\varphi k+\varphi}$ in absolute value. Hence
\[
\abs{a_i\ghat_i(v)-a_ig_i(v)}\le\frac{\theta A_0}D\cdot C\sqrt D\cdot D^{2\varphi(k+1)}\le CD^{-\frac12+\frac1{50}}\le D^{-\varphi},
\]
and $v$ is not in case (c).

Now suppose that $\sqrt D\le\deg_i(v)\le D$. We apply McDiarmid's inequality. The register $\ghat_i(v)$ is a function of two kinds of independent indicators.
\begin{itemize}
\item The indicators of the at most $D$ edges $vw$ with $w\in N_i(v)$. Each of them influences one summand, and changes $\ghat_i(v)$ by at most $CD^{2\varphi k+\varphi}$.
\item The indicators of the edges of $K'$ that belong to a set in $\Yk(w;K')$ for some $w\in N_i(v)$. There are at most $CD^{1+\varphi(k+1)}$ such edges. Each of them influences at most $CD^{\varphi k}$ summands, and changes $\ghat_i(v)$ by at most $CD^{\varphi k}\cdot D^{2\varphi k+\varphi}$.
\end{itemize}
The sum of the squares of all influences is at most
\[
CD\cdot D^{2(2\varphi k+\varphi)}+CD^{1+\varphi(k+1)}\cdot D^{2(3\varphi k+\varphi)}\le CD^{1+7\varphi(k+1)}=CD^{1.07}.
\]
The vertex $v$ is in case (c) if $\ghat_i(v)$ deviates from its expectation by more than $\frac{D^{-\varphi}}{a_i}=\frac{D^{1-\varphi}}{\theta A_0}$. By \cref{thm:mcdiarmid}, this happens with probability at most
\[
2\exp\bigl(-c\,D^{2-2\varphi-1.07}\bigr)\le2e^{-\sqrt D}
\]
for some constant $c>0$ and $D$ large enough. By \eqref{eq:many} with $y=\sqrt D$, the expected weight of the vertices in case (c) is at most $2e^{-\sqrt D}\bigl(\frac{4rD+2r}{\sqrt D}+r\bigr)$, which is again tiny.
\end{proof}

\subsection{Loads}

We now turn to the loads in \eqref{eq:loads}. The next lemma says that the load of an active vertex does not jump. This is the reason for decreasing the scale slowly, and it uses that the surrogates are nonnegative.

\begin{lemma}\label{lem:nojump}
For every $i<s$ and $v\in T_i$ we have $a_ig_i(v)\le\theta\bigl(1+\sum_{j<i}a_jg_j(v)\bigr)$.
\end{lemma}
\begin{proof}
By \eqref{eq:asum}, $a_ig_i(v)=a_0g_i(v)+\theta\sum_{j<i}a_jg_i(v)$. For $j<i$ we have $N_i(v)\subseteq N_j(v)$, and since $h\ge0$ this implies $g_i(v)\le g_j(v)$. For the first term, $h_w\le1+\err_w$, and so $g_i(v)\le n+\sum_w\err_w\le2n$ by (G1). Since $a_0=\frac\theta{2n}$, we get $a_0g_i(v)\le\theta$.
\end{proof}

From here on we assume that $D_*$ is so large that $\sum_{i<s}D_i^{-\varphi}\le\gamma$, which is possible by \eqref{eq:geom}.

\begin{lemma}[Ordinary vertices]\label{lem:ordinary}
Let $v$ be an ordinary vertex. Then $L_v\le\frac54$ and $\LS_v\le\frac52$. If $v$ retires by load, then $L_v\ge1-\gamma$.

More generally, let $v\in T_i$ be a vertex that is not in $B_0\cup\dots\cup B_{i-1}$. Then $\sum_{j<i}a_jg_j(v)\le1+\gamma$.
\end{lemma}
\begin{proof}
We start with the last statement. Since $v$ is active in stage $i$, it did not retire by load before. So $\sum_{j<i}a_j\ghat_j(v)<1$. Since $v\notin B_j$ for $j<i$, each $a_j\ghat_j(v)$ differs from $a_jg_j(v)$ by at most $D_j^{-\varphi}$. These errors add up to at most $\gamma$.

Now let $v$ be ordinary, and let $i$ be the last stage with $v\in T_i$. By the above and \cref{lem:nojump},
\[
L_v=\sum_{j\le i}a_jg_j(v)\le(1+\gamma)+\theta(2+\gamma)\le1+4\gamma\le\tfrac54,
\]
since $\theta\le\gamma\le\frac1{16}$. By \cref{cor:certified}(i), $\one_S(w)\le2h_w$ for every $w$, and so $\LS_v\le2L_v\le\frac52$. If $v$ retires by load at stage $i$, then $\sum_{j\le i}a_j\ghat_j(v)\ge1$, and hence $L_v\ge1-\gamma$.
\end{proof}

For exceptional vertices we have no good bound on the load. But their number drops so fast with the scale that even a crude bound is enough.

\begin{lemma}[Exceptional vertices]\label{lem:exload}
If $D_*$ is large enough, then $\Eone \Bigl[\,\sum_{v\in B}\wt(v)(1+\LS_v)\Bigr]\le\dfrac{\omega\gamma}{20}\,r$.
\end{lemma}
\begin{proof}
Let $v\in B$, and let $i$ be the first stage with $v\in B_i$. The stages before $i$ contribute at most $2\sum_{j<i}a_jg_j(v)\le2(1+\gamma)\le3$ to $\LS_v$, by \cref{lem:ordinary}. A stage $j\ge i$ contributes at most $a_j\deg_j(v)$. If $\deg_j(v)\le D_j$, this is at most $a_jD_j=\theta A_0$. Since $D_{s-1}>1$, there are at most $1+\frac{\ln D_i}{\ln(1+\theta)}\le1+\frac2\theta\ln D_i$ stages from stage $i$ on. If $\deg_j(v)>D_j$, then $\wt(v)\,a_j\deg_j(v)$ is part of $a_j\Xi_j$. Summing over all exceptional vertices,
\[
\sum_{v\in B}\wt(v)(1+\LS_v)\le\sum_{i<s}\wt(B_i)\bigl(4+A_0+2A_0\ln D_i\bigr)+\sum_{j<s}a_j\Xi_j .
\]
By \cref{lem:exceptional,lem:excess}, the expectation of the right-hand side is at most
\[
r\sum_{i<s}\Bigl(D_i^{-4}(4+A_0+2A_0\ln D_i)+A_0D_i^{-13}\Bigr).
\]
By \eqref{eq:geom} this is as small as we like when $D_*$ is large.
\end{proof}

By Markov's inequality, with probability at least $1-\frac\omega{20}$ we have
\begin{equation}\label{eq:B}
\sum_{v\in B}\wt(v)(1+\LS_v)\le\gamma r .
\end{equation}
In particular, there are at most $\gamma r$ exceptional vertices. The next two lemmas are consequences of this event.

\begin{lemma}[Surrogate load and true load]\label{lem:compare}
If \eqref{eq:B} holds, then $\sum_{v\in S}\abs{L_v-\LS_v}\le2\gamma r$.
\end{lemma}
\begin{proof}
For $v\in S$ we have
\[
\abs{L_v-\LS_v}\le\sum_{i<s:\,v\in T_i}a_i\sum_{w\in N_i(v)}\abs{h_w-\one_S(w)}=\sum_{i<s:\,v\in T_i}a_i\sum_{w\in N_i(v)}\err_w .
\]
Sum over $v\in S$, and exchange the order of summation. The relation $w\in N_i(v)$ is symmetric. So $\err_w$ is multiplied by $\sum_{i<s:\,w\in T_i}a_i\abs{N_i(w)\cap S}=\LS_w$, and we get
\[
\sum_{v\in S}\abs{L_v-\LS_v}\le\sum_w\err_w\LS_w\le\tfrac52\sum_w\err_w+\sum_{w\in B}\err_w\LS_w\le\tfrac14\gamma r+\gamma r .
\]
The second inequality uses \cref{lem:ordinary} for ordinary vertices, and the last one uses (G1) and \eqref{eq:B}.
\end{proof}

\begin{lemma}[Retiring by degree is rare]\label{lem:degree}
If \eqref{eq:B} holds, then at most $\gamma r$ ordinary vertices of $S$ retire by degree.
\end{lemma}
\begin{proof}
Let $v\in S$ be an ordinary vertex that retires by degree at stage $i$. It has more than $\frac12q_iD_i$ sampled edges. Since $v$ is not in case (d) of \cref{def:exceptional}, $\deg_i(v)\ge\frac14D_i$. On the other hand, $a_i\abs{N_i(v)\cap S}\le\LS_v\le\frac52$, so
\[
\abs{N_i(v)\cap S}\le\frac{5D_i}{2\theta A_0}\le\frac{D_i}8 ,
\]
because $\theta A_0\ge20$. Hence at least $\frac18D_i$ of the vertices in $N_i(v)$ belong to $U$. For each such vertex $u$, the vertex $v$ is counted in $\abs{N_i(u)\cap S}$, so the pair contributes $a_i$ to $\LS_u$. In total, $v$ is responsible for at least $\frac18a_iD_i=\frac18\theta A_0$ of the sum $\sum_{u\in U}\LS_u$, and different vertices $v$ are responsible for different parts. Since
\[
\sum_{u\in U}\LS_u\le\tfrac52\abs U+\sum_{u\in B}\LS_u\le5Ar+\gamma r\le(5A+1)r ,
\]
there are at most $\frac{8(5A+1)r}{\theta A_0}\le\gamma r$ such vertices, by the choice of $A_0$.
\end{proof}

\subsection{The number of selected edges}

\begin{lemma}\label{lem:size}
There is a constant $A'$ such that $\abs{\Jhat}\le A'r$ with probability at least $1-\frac\omega{20}$ under $\Pone$.
\end{lemma}
\begin{proof}
By Markov's inequality, it is enough to show that $\Eone \abs{\Jhat}\le Cr$. Consider the edges of $J$ that arrive after \Select{} has finished. Those with both endpoints in $T=T_s$ belong to $J_s$. By \eqref{eq:Jsize} there are at most $2rD_s+\Xi_s\le2rD_*+\Xi_s$ of them, and the expectation of this number is at most $Cr$.

Every other edge $e$ is selected with probability at most $x_e+n^{-2}$, where the second term comes from the rounding. All the roundings together contribute at most $1\le r$ to the expectation. So we have to bound the sum of $x_e$ over these edges. Note that an edge $e=uv$ that arrives after the end belongs to $J_i$ for every $i$ with $u,v\in T_i$. We distinguish three types of edges.
\begin{itemize}
\item \emph{Both endpoints are in $S$.} One of them is in the vertex cover $Z_J$. So the sum of $x_e$ over these edges is at most $\sum_{z\in Z_J\cap S}\LS_z$.
\item \emph{One endpoint is in $S$ and the other one in $U$.} The sum over these edges is at most $\sum_{u\in U}\LS_u$.
\item \emph{Both endpoints are in $U$.} Charge $x_e$ to the endpoint that retired first, say to $v$, and suppose that it retired at stage $i$. Then $x_e=\sum_{j\le i}a_j\le\frac{2A_0}{D_i}$ by \eqref{eq:asum}, and $e\in J_i$. So $v$ is charged at most $\frac{2A_0}{D_i}\deg_i(v)$. This is at most $2A_0$ if $\deg_i(v)\le D_i$. Otherwise it is part of $\frac{2A_0}{D_i}\Xi_i$. Altogether, these edges contribute at most $2A_0\abs U+2A_0\sum_i\Xi_i/D_i$.
\end{itemize}
By \cref{lem:ordinary}, $\LS_v\le\frac52$ for every ordinary vertex. Since $\abs{Z_J}\le2r$ and $\abs U\le2Ar$,
\begin{equation}\label{eq:coverload}
\sum_{z\in Z_J\cap S}\LS_z\le5r+\sum_{v\in B}\LS_v\qquad\text{and}\qquad\sum_{u\in U}\LS_u\le5Ar+\sum_{v\in B}\LS_v .
\end{equation}
By \cref{lem:exload,lem:excess}, all these expressions have expectation at most $Cr$.
\end{proof}

\subsection{A large matching among the selected edges}

We are almost done. The remaining step is to turn loads into a matching. This is done by the following simple observation.

\begin{lemma}[From weights to a matching]\label{lem:round}
Let $\Gamma$ be a graph with edge weights $x_e\ge0$, such that the total weight of the edges at every vertex is at most $2$. Select every edge $e$ independently, with probability at least $\min\{1,x_e\}$. Then the expected size of a maximum matching among the selected edges is at least $\frac1{16}\sum_ex_e$.
\end{lemma}
\begin{proof}
Since $x_e\le2$, we have $\frac{x_e}8\le\min\{1,x_e\}$. So we may generate the selection such that each edge is first marked with probability $\frac{x_e}8$, independently, and all marked edges are selected. Consider the marked edges that do not share a vertex with another marked edge. They form a matching. The other edges at the two endpoints of $e$ have total weight at most $4$. Hence the probability that $e$ is marked and no edge that touches $e$ is marked is at least $\frac{x_e}8\bigl(1-\frac48\bigr)=\frac{x_e}{16}$.
\end{proof}

We want to apply this to the edges between certified vertices. The procedure loses the edges that arrive while it is running, so we first check that this loss is small.

\begin{lemma}[Little load is lost during the training]\label{lem:late}
With probability at least $1-\frac\omega{20}$ under $\Pone$, we have $0\le\sum_{v\in S}(\LS_v-\Llate_v)\le\gamma r$.
\end{lemma}
\begin{proof}
Let $v\in S$. Write $\LS_v$ as a sum over pairs of a stage $i$ and a vertex $w\in N_i(v)\cap S$, where each pair contributes $a_i$. The sum $\Llate_v$ consists of those pairs for which the edge $vw$ arrives after \Select{} has finished. So $\LS_v-\Llate_v$ is the contribution of the edges of $J_i$ that arrive during the rest of the procedure. Condition on everything up to the second interval of stage $i$. The whole procedure takes at most an $\alpha_0$ fraction of the time that remains at $t_1$. The later we look, the smaller is the part of the remaining time that the rest of the procedure takes. So at this point it is still at most an $\alpha_0$ fraction, and every edge of $J_i$ arrives during the rest of the procedure with probability at most $\alpha_0$. We sum over $i$ and $v$, and note that each edge of $J_i[S]$ is counted twice and has an endpoint in $Z_J\cap S$. This gives
\[
\Eone \sum_{v\in S}(\LS_v-\Llate_v)\le2\alpha_0\Eone \sum_{i<s}a_i\abs{J_i[S]}\le2\alpha_0\Eone \sum_{z\in Z_J\cap S}\LS_z\le12\alpha_0r .
\]
The last step uses \eqref{eq:coverload} and \cref{lem:exload}. By \eqref{eq:alpha}, $12\alpha_0r\le\frac{\omega\gamma}{20}r$, and the lemma follows from Markov's inequality.
\end{proof}

\begin{proof}[Proof of \cref{lem:sampling}]
We already know that $\abs{\Jhat}\le A'r$ with high enough probability. It remains to find a large matching in $\Jhat[F]$. Assume that \eqref{eq:B} and the event of \cref{lem:late} hold.

Let $M_J$ be a maximum matching in $J[F]$, chosen at time $t_1$. We discard some of its edges.
\begin{itemize}
\item We discard the edges that contain an exceptional vertex. There are at most $\gamma r$ exceptional vertices by \eqref{eq:B}, so we lose at most $\gamma r$ edges.
\item We discard the edges that contain a vertex of $F\setminus S$. By (G1), we lose at most $\frac1{10}\gamma r$ edges.
\item We discard the edges that contain an ordinary vertex of $S$ that retires by degree. By \cref{lem:degree}, we lose at most $\gamma r$ edges.
\item We discard the edges that arrive while \Select{} is running. Their expected number is at most $\alpha_0r$, so the probability that there are more than $\gamma r$ of them is at most $\frac{\alpha_0}\gamma\le\frac\omega{240}$.
\end{itemize}
So, outside an event of probability at most $\frac\omega{20}$, we discard at most $4\gamma r$ edges. All remaining edges arrive after \Select{} has finished, and their endpoints are ordinary vertices of $S$ that do not retire by degree. Let $k_1$ be the number of remaining edges with both endpoints in $T$, and let $k_2$ be the number of the others. Then
\begin{equation}\label{eq:k1k2}
k_1+k_2\ge\nu(J[F])-4\gamma r .
\end{equation}

The $k_1$ edges of the first kind are all selected, since they have $p_e=1$. So $\nu(\Jhat[F])\ge k_1$.

Consider the $k_2$ edges of the second kind. Each of them has an endpoint that retired, and it must have retired by load. Choose one such endpoint for each edge, and let $\Lambda$ be the set of the $k_2$ chosen vertices. By \cref{lem:ordinary}, $L_v\ge1-\gamma$ for $v\in\Lambda$. Going from $L_v$ to $\LS_v$ and then to $\Llate_v$, with \cref{lem:compare,lem:late}, we obtain
\begin{equation}\label{eq:lateload}
\sum_{v\in\Lambda}\Llate_v\ge(1-\gamma)k_2-2\gamma r-\gamma r\ge k_2-4\gamma r .
\end{equation}

Let $\Gamma$ be the graph of all edges of $J[S]$ that arrive after \Select{} has finished, with the weights $x_e$. The total weight at a vertex $v\in S$ is $\Llate_v$. We would like to apply \cref{lem:round}, but some vertices may have a load larger than $2$. We show that they carry only little load. By \cref{lem:ordinary}, $L_v\le\frac54<\frac32$ for ordinary vertices, and so
\[
\sum_{v\in S}\Bigl[\Llate_v-\tfrac32\Bigr]_+\le\sum_{v\in S}\Bigl[\LS_v-\tfrac32\Bigr]_+\le\sum_{v\in S\setminus B}\abs{\LS_v-L_v}+\sum_{v\in B}\LS_v\le3\gamma r .
\]
If $\Llate_v>2$, then $\Llate_v\le4\bigl(\Llate_v-\frac32\bigr)$. So the vertices of $S$ with late load more than $2$ have total late load at most $12\gamma r$. We delete these vertices from $\Gamma$. By \eqref{eq:lateload}, the total weight of $\Gamma$ was at least $\frac12(k_2-4\gamma r)$, since every edge is counted at most twice in $\sum_{v\in\Lambda}\Llate_v$. So the total weight that remains is at least $\frac12k_2-14\gamma r$. Now all weights at a vertex add up to at most $2$. By \cref{lem:round}, the expected size of a maximum matching in $\Jhat[S]\subseteq\Jhat[F]$ is at least $\frac1{16}\bigl(\frac12k_2-14\gamma r\bigr)\ge\frac{k_2}{32}-\gamma r$. Here the expectation is over the coins of the selection, and everything that happened before is fixed.

The two bounds together give
\[
\E\,\nu(\Jhat[F])\ge\max\Bigl\{k_1,\frac{k_2}{32}-\gamma r\Bigr\}\ge\frac{k_1+32\bigl(\frac{k_2}{32}-\gamma r\bigr)}{33}\ge\frac{k_1+k_2}{33}-\gamma r\ge\frac{\nu(J[F])}{33}-2\gamma r ,
\]
where the last step is \eqref{eq:k1k2}.

Finally, we pass from the expectation to a statement that holds with high probability. For every edge of $J$ choose an endpoint in $Z_J$, and group the coins of the edges according to this endpoint. There are at most $2r$ groups, and they are independent. Changing the coins of one group changes the set $\Jhat$ only at one vertex, and so it changes $\nu(\Jhat[F])$ by at most $1$. By McDiarmid's inequality,
\[
\Pr\Bigl[\nu(\Jhat[F])<\E\nu(\Jhat[F])-\gamma r\Bigr]\le\exp\Bigl(-\frac{2\gamma^2r^2}{2r}\Bigr)=e^{-\gamma^2r} ,
\]
and this is at most $\frac\omega{20}$ when $r\ge r_0$ for a suitable constant $r_0$.

We collected the following failure probabilities: $\frac\omega{10}$ for the event $\good$, and $\frac\omega{20}$ for each of the events in \eqref{eq:B}, in \cref{lem:size}, in \cref{lem:late}, in the count of the discarded edges, and in the last step. The sum is less than $\omega$.
\end{proof}

\section{Prices and the Potential}\label{sec:prices}

In this section we define the prices and the potential function, and we prove the properties that were announced in \cref{sec:ov-prices}. There is no stream in this section. We fix two parameters $0<\mu\le1$ and $0<\tau\le1$.

Let $\Gamma$ be a bipartite graph on $V$. For $y\in[0,1]^V$ define
\[
f_\Gamma(y)=\sum_{v\in V}\Bigl(y_v+\frac\mu2y_v^2\Bigr)+\frac1{2\tau}\sum_{uv\in\Gamma}[1-y_u-y_v]_+^2 ,
\]
where $[a]_+=\max\{a,0\}$. This function is continuously differentiable and $\mu$-strongly convex. So it has a unique minimizer $y^*=y^*(\Gamma)$ in $[0,1]^V$. We call $y^*_v$ the \emph{price} of $v$, and we call
\[
\Phi(\Gamma)=\min_{y\in[0,1]^V}f_\Gamma(y)=f_\Gamma(y^*)
\]
the \emph{potential} of $\Gamma$. The \emph{deficit} of an edge $uv$ is $1-y^*_u-y^*_v$. Adding edges to $\Gamma$ can only increase $f_\Gamma$, so $\Phi$ is monotone.

The first lemma relates the prices to matchings, says that the potential is robust, and says that the edges of $\Gamma$ itself are almost covered.

\begin{lemma}\label{lem:phi}
Let $\Gamma,\Gamma_1,\Gamma_2$ be bipartite graphs on $V$.
\begin{enumerate}[label=(\alph*)]
\item $\sum_vy^*_v\le\Phi(\Gamma)\le\bigl(1+\frac\mu2\bigr)\nu(\Gamma)$.
\item Let $W\subseteq V$, and suppose that every edge of $\Gamma_1$ that avoids $W$ belongs to $\Gamma_2$. Then $\nu(\Gamma_1)\le\nu(\Gamma_2)+\abs W$ and $\Phi(\Gamma_1)\le\Phi(\Gamma_2)+\bigl(1+\frac\mu2\bigr)\abs W$.
\item Every edge of $\Gamma$ has deficit at most $(1+\mu)\tau$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first inequality is clear from the definition of $f_\Gamma$. For the second one, take a vertex cover of size $\nu(\Gamma)$, which exists by K\H{o}nig's theorem, and let $y$ be its indicator vector. Then $1-y_u-y_v\le0$ for every edge, so $f_\Gamma(y)=(1+\frac\mu2)\nu(\Gamma)$.

(b) The first part is clear, since at most $\abs W$ edges of a matching contain a vertex of $W$. For the second part, let $y$ be the minimizer for $\Gamma_2$, and change $y_v$ to $1$ for all $v\in W$. This increases the first sum in $f$ by at most $(1+\frac\mu2)\abs W$. Edges that contain a vertex of $W$ are now covered, and all other edges of $\Gamma_1$ belong to $\Gamma_2$. So the second sum in $f_{\Gamma_1}$ is at most what it was in $f_{\Gamma_2}$.

(c) Let $uv\in\Gamma$ be an edge with a positive deficit. Then $y^*_u<1$, and hence $\partial_uf_\Gamma(y^*)\ge0$, that is,
\[
1+\mu y^*_u-\frac1\tau\sum_{v':\,uv'\in\Gamma}[1-y^*_u-y^*_{v'}]_+\ge0 .
\]
The sum contains the term of $v$. So the deficit of $uv$ is at most $\tau(1+\mu y^*_u)\le(1+\mu)\tau$.
\end{proof}

The next lemma is the reason for introducing the potential. If we add a matching whose edges have a substantial deficit, then the potential increases by an amount proportional to the size of the matching. This would not be true for the size of the minimum vertex cover.

\begin{lemma}[New edges increase the potential]\label{lem:gain}
Let $\Gamma$ be a bipartite graph, and let $N$ be a matching that is disjoint from $\Gamma$, such that $\Gamma\cup N$ is bipartite. Suppose that every edge of $N$ has deficit at least $2\tau$ with respect to $y^*(\Gamma)$. Then $\Phi(\Gamma\cup N)\ge\Phi(\Gamma)+\frac{\mu\tau^2}4\abs N$.
\end{lemma}
\begin{proof}
Let $y^*$ be the minimizer for $\Gamma$, and let $y$ be the minimizer for $\Gamma\cup N$. By \eqref{eq:strong}, $f_\Gamma(y)\ge\Phi(\Gamma)+\frac\mu2\lVert y-y^*\rVert_2^2$. Therefore
\[
\Phi(\Gamma\cup N)=f_\Gamma(y)+\frac1{2\tau}\sum_{uv\in N}[1-y_u-y_v]_+^2\ge\Phi(\Gamma)+\frac\mu2\lVert y-y^*\rVert_2^2+\frac1{2\tau}\sum_{uv\in N}[1-y_u-y_v]_+^2 .
\]
The edges of $N$ are disjoint, so we can consider them one by one. Let $uv\in N$, and let $\lambda=(y_u-y^*_u)+(y_v-y^*_v)$ be the increase of the total price of this edge. By the Cauchy--Schwarz inequality, $uv$ contributes at least $\frac\mu4\lambda^2$ to the first term. Its deficit at $y$ is at least $2\tau-\lambda$. So if $\lambda\ge\tau$, the first contribution is at least $\frac{\mu\tau^2}4$. If $\lambda<\tau$, the second contribution is at least $\frac{\tau^2}{2\tau}=\frac\tau2\ge\frac{\mu\tau^2}4$.
\end{proof}

The last property is that prices can be computed locally. Consider the iteration
\begin{equation}\label{eq:gd}
y^{(0)}=0,\qquad y^{(l+1)}=\Pi\bigl(y^{(l)}-\sigma\nabla f_\Gamma(y^{(l)})\bigr),
\end{equation}
where $\Pi$ rounds every coordinate to the nearest point of $[0,1]$. To compute $y^{(l+1)}_v$ we only need to know $y^{(l)}_v$ and $y^{(l)}_u$ for the neighbors $u$ of $v$. So $y^{(l)}_v$ is a function of the $l$-ball of $v$.

\begin{lemma}[Prices are local]\label{lem:local-prices}
Suppose that $\Gamma$ has maximum degree at most $\Delta$, where $\Delta\ge1$, and let $\sigma=\bigl(\mu+\frac\Delta\tau\bigr)^{-1}$. After $\ceil{\frac1{\sigma\mu}\ln\frac1\tau}$ steps of \eqref{eq:gd}, every coordinate is within $\tau$ of the price $y^*_v$. Isolated vertices keep the value $0$.
\end{lemma}
\begin{proof}
We show that one step of the iteration contracts distances in the maximum norm by a factor of $1-\sigma\mu$. Since $y^*$ is a fixed point of the iteration, and the initial distance is at most $1$, this gives a distance of at most $(1-\sigma\mu)^l\le e^{-\sigma\mu l}$ after $l$ steps, which is at most $\tau$ for the number of steps in the lemma.

Let $y,y'\in[0,1]^V$, and let $\lambda=y-y'$. For an edge $uv$ we can write $[1-y_u-y_v]_+-[1-y'_u-y'_v]_+=-c_{uv}(\lambda_u+\lambda_v)$ for some $c_{uv}\in[0,1]$. So after one step, and before the rounding, the difference in the coordinate $v$ is
\[
\lambda_v-\sigma\mu\lambda_v-\frac\sigma\tau\sum_{u:\,uv\in\Gamma}c_{uv}(\lambda_u+\lambda_v)
=\Bigl(1-\sigma\mu-\frac\sigma\tau\sum_uc_{uv}\Bigr)\lambda_v-\frac\sigma\tau\sum_uc_{uv}\lambda_u .
\]
By the choice of $\sigma$, the coefficient of $\lambda_v$ is nonnegative. Hence the absolute value is at most
\[
\Bigl(1-\sigma\mu-\frac\sigma\tau\sum_uc_{uv}\Bigr)\lVert\lambda\rVert_\infty+\frac\sigma\tau\sum_uc_{uv}\lVert\lambda\rVert_\infty=(1-\sigma\mu)\lVert\lambda\rVert_\infty .
\]
Rounding to $[0,1]$ does not increase distances.

If $v$ is isolated, then $\partial_vf_\Gamma(y)=1+\mu y_v>0$, so $y_v$ stays at $0$.
\end{proof}

\section{Streams of Known Length}\label{sec:known}

We now put the pieces together. The goal of this section is to prove the following theorem.

\begin{theorem}\label{thm:known}
For all $\eps,\delta\in(0,\frac12]$ there are constants $r_0$ and $\bar A$, and a one-pass algorithm, with the following property. Let $G$ be a graph with $r=\nu(G)\ge r_0$, whose edges arrive in a uniformly random order, and suppose that the algorithm knows the number of edges of $G$. Then at the end the algorithm stores a set $K$ of edges, such that with probability at least $1-\delta$,
\[
\abs K\le\bar Ar\qquad\text{and}\qquad\nu(K)\ge(1-\eps)r .
\]
\end{theorem}

The algorithm does not need to know $r$. We will bound its space in \cref{sec:unknown}.

\subsection{A local matching algorithm}

We need to compute a nearly maximum matching in a graph of bounded degree by a local rule. That this is possible was observed by Nguyen and Onak~\cite{NO08}. The following version is enough for us. In this lemma, every vertex carries a constant number of independent random bits in its label. We say that a matching is computed with radius $R$ if, for every vertex $v$, the edge of the matching at $v$ (or the fact that there is none) depends only on the type of the $R$-ball of $v$.

\begin{lemma}[Local matching]\label{lem:local-matching}
For all constants $d$, $\rho\in(0,1]$ and $\omega\in(0,1)$ there are a constant $R$ and an algorithm with radius $R$ that uses a constant number of random bits per vertex, such that the following holds. On every graph $\Gamma$ of maximum degree at most $d$ with $\nu(\Gamma)\le r$, it computes a matching $M$ with $\abs M\ge\nu(\Gamma)-\rho r$, with probability at least $1-\omega$.
\end{lemma}
\begin{proof}
Let $\ell=\ceil{4/\rho}$. Start with $M=\emptyset$, and repeat the following round $Q$ times, for a constant $Q$ that we choose below. Every vertex tosses a fair coin. Consider the components of the graph that is induced by the vertices whose coin shows heads. In each component that has at most $\ell+1$ vertices, and that no edge of $M$ leaves, replace the edges of $M$ inside the component by a maximum matching of the component. Ties are broken according to the names of the vertices.

In each round, the decisions depend only on a neighborhood of radius $O(\ell)$. So the whole algorithm has constant radius. The size of $M$ never decreases.

Suppose that $\abs M<\nu(\Gamma)-\rho r$ before some round. By \cref{lem:augment} there are at least $\rho r/2$ vertex-disjoint $M$-augmenting paths with at most $\ell$ edges. Fix one of them. It has at most $\ell+1$ vertices, and these have at most $(\ell+1)d$ neighbors. So with probability at least $2^{-(\ell+1)(d+1)}$, all vertices of the path show heads, and all their neighbors outside the path show tails. In this case the vertex set of the path is a component. No edge of $M$ leaves it, because the inner vertices of the path are matched along the path and the two ends are not matched. So this component gains at least one edge. It follows that the expected increase of $\abs M$ in this round is at least $\iota r$, where $\iota=\frac\rho2\,2^{-(\ell+1)(d+1)}$.

Let $P$ be the probability that $\abs M<\nu(\Gamma)-\rho r$ after the last round. Since $\abs M$ never decreases, the same inequality holds before each of the $Q$ rounds with probability at least $P$. So the expected total increase is at least $Q\cdot P\cdot\iota r$. But the total increase is at most $r$. Hence $P\le\frac1{\iota Q}$, and we choose $Q\ge\frac1{\iota\omega}$.
\end{proof}

\subsection{Constants}\label{sec:constants}

The following constants depend only on $\eps$ and $\delta$. The reader may skip them and return when they are used.
\begin{center}\small
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{@{}ll@{}}
$\ell=\ceil{4/\eps}$ & the length of augmenting paths\\
$\kappa=\frac14\eps2^{-\ell}$ & the relative gain of a phase is $\kappa/2$\\
$\rho=1/\ceil{8/\kappa}$ & the relative size of various losses; note that $\rho\le\kappa/8$\\
$\mu=\rho/8,\;\;\tau=\rho/32$ & the parameters of the potential\\
$\Nts$ & the number of tests, defined below\\
$\lambda_0=\frac{2\rho}{5\Nts},\;\;\gamma=\frac{\lambda_0}{198}$ & the size of a successful test; the accuracy in \cref{lem:sampling}\\
$g_0=\frac{\mu\tau^2\lambda_0}{264}$ & the potential increases by $g_0r/2$ in each round\\
$\Nph=\ceil{2/\kappa},\;\;\Nrd=\ceil{4/g_0}+1$ & the number of phases, and of rounds per phase\\
$\Nev=1+4\Nph+\Nph\Nrd(\Nts+1)$ & the number of events that may fail\\
$\omega=\delta/\Nev$ & the probability with which each of them may fail
\end{tabular}
\end{center}
A \emph{test} is a pair $\pi=(\pi_L,\pi_R)$ of multiples of $\tau$ in $[0,1]$ with $\pi_L+\pi_R\le1-4\tau$. Since $1/\tau$ is an integer, $1$ is a multiple of $\tau$. The number of tests is $\Nts$.

All other constants are chosen along the way. In each phase and each round we choose parameters for \Trim{} and for \Select{}. These depend on the current bound $\abs K\le Ar$, and they determine the bound for the next round. All parameters are fixed in advance, so the schedule is fixed in advance as well. The time up to the end of the last round is called the \emph{training}. Since the rates in \Trim{} and the fraction $\alpha$ in \cref{lem:sampling} can be chosen as small as we like, we can make sure that the whole training takes time at most $\frac{\omega\rho}{32}$.

\subsection{The algorithm}

The algorithm starts with $K=\emptyset$. It works in $\Nph$ phases, and each phase consists of $\Nrd$ rounds. The purpose of a phase is to increase $\nu(K)$ by a constant fraction of $r$, unless it is already large enough. The purpose of a round is to increase the potential.

\begin{algobox}{One phase}
Let $H$ be the kept set $K$ at the beginning of the phase.
\begin{enumerate}
\item \emph{Setup.} Perform \Trim$(H;p_1,d_1)$, and let $X_F$ be the set of endpoints of the sampled edges. Every vertex draws the random bits for \cref{lem:local-matching}, with parameters $d_1$, $\rho$ and $\omega$. It also draws a random color, L or R.
\item \emph{Rounds.} Repeat $\Nrd$ times. Let $K$ be the current kept set.
\begin{enumerate}[label=(\roman*)]
\item Perform \Trim$(K;p_2,d_2)$.
\item Let $J$ be the set of bichromatic edges that do not belong to $K$ and that have not arrived.
\item Run \Select{} for all the local rules $b^\pi$ defined below, one for each test $\pi$.
\item Add the edges that are selected by the resulting rules to the kept set.
\end{enumerate}
\end{enumerate}
\end{algobox}

An edge is \emph{bichromatic} if its endpoints have different colors, and \emph{monochromatic} otherwise. Before we define the rules $b^\pi$, we describe what they are supposed to compute.

Let $H'$ and $\Ho$ be the graphs that are obtained from $H$ by the trimming in the setup. The random bits of the phase determine a matching $M$ in $\Ho$, by \cref{lem:local-matching}. Let
\[
F=V\setminus\{v:\ v\text{ is an endpoint of a monochromatic edge of }M\} .
\]
The monochromatic edges of $M$ are frozen, and $F$ is the set of the remaining vertices. The sets $M$ and $F$ are fixed for the entire phase. For a kept set $K\supseteq H$ let
\[
\Kx=\{uv\in K:\ u,v\in F,\ uv\text{ is bichromatic}\} .
\]
This is a bipartite graph. We would like to compute its prices, and to keep future edges whose endpoints both belong to $F$ and have small prices. The problem is that $\Kx$ does not have bounded degree. Moreover, a local rule on the trimmed graph $\Ko$ does not have access to $F$, since $F$ was defined by the graph $\Ho$. The rule $b^\pi$ tries to reconstruct $F$ and the prices from $\Ko$.

For this purpose the labels contain the following information. The label of a vertex contains its random bits and its color in this phase, and whether it belongs to $X_F$. The label of an edge says whether it belongs to $H$.

\begin{algobox}{The local rule $b^\pi$, evaluated on $\Ko$}
\begin{enumerate}
\item Let $\Htil$ be the set of edges of $\Ko$ that belong to $H$ and avoid $X_F$. Then delete from $\Htil$ all vertices whose degree in it is larger than $d_1$.
\item Run the algorithm of \cref{lem:local-matching} on $\Htil$, with the random bits of the phase. Let $\Ft$ be the set of vertices that are not endpoints of a monochromatic edge of the resulting matching.
\item Let $\Kt$ be the set of bichromatic edges of $\Ko$ with both endpoints in $\Ft$. Compute approximate prices $\yhat$ on $\Kt$, by the iteration \eqref{eq:gd} with the number of steps given in \cref{lem:local-prices} for $\Delta=d_2$.
\item Accept $v$ if $v\in\Ft$ and $\yhat_v\le\pi_L$ (if $v$ has color L) or $\yhat_v\le\pi_R$ (if $v$ has color R).
\end{enumerate}
\end{algobox}

This is a local rule of constant radius. An isolated vertex of $\Ko$ is isolated in $\Htil$ and in $\Kt$. So it is not matched, its price is $0$, and it is accepted, as required. We write $F_\pi\subseteq\Ft$ for the set of vertices that are accepted by $b^\pi$.

Let us stress that the algorithm never evaluates these rules. It cannot, since it does not know $\Ko$. It only uses the surrogates from \cref{lem:surrogate}, inside the procedure \Select{}.

\subsection{Good events}

Fix a maximum matching $\Mst$ of $G$. We list the events that we need, and bound the probability that they fail. There are $\Nev$ of them, and each fails with probability at most $\omega$. So with probability at least $1-\delta$ all of them hold. In each phase and round, we bound the failure probability conditioned on everything that happened before, and we assume that no event has failed so far. In particular, $\abs K\le Ar$ for the bound $A$ that belongs to the current round.

\begin{enumerate}[label=(E\arabic*)]
\item\label{ev:training} \emph{At most $\frac{\rho r}{32}$ edges of $\Mst$ arrive during the training.} The expected number is at most $\frac{\omega\rho}{32}r$, so this follows from Markov's inequality.
\end{enumerate}

\noindent For each phase we need the following events.
\begin{enumerate}[label=(E\arabic*),resume]
\item\label{ev:ZF} \emph{$\Ho$ consists of the edges of $H$ that avoid a set $Z_F$ with $\abs{Z_F}\le\frac{\kappa r}8$.} By \eqref{eq:Z} and Markov's inequality, this holds if $p_1$ is small enough and $d_1$ is large enough.
\item\label{ev:M} \emph{$\abs M\ge\nu(\Ho)-\rho r$.} This is \cref{lem:local-matching}.
\item\label{ev:balls} \emph{$\sum_v(\beta_v-1)^2\le C_Fr$, where $\beta_v$ is the number of vertices within distance $R_F+1$ from $v$ in $H'$.} Here $R_F$ is a constant such that membership in $F$ depends only on the $R_F$-ball in $\Ho$. To prove it, note that $(\beta_v-1)^2$ is the number of pairs $(z_1,z_2)$ of vertices other than $v$ within this distance. For each pair, take the union of two shortest paths in $H'$ from $v$ to $z_1$ and $z_2$, and choose a spanning tree of the union with root $v$. This tree has at most $2R_F+3$ vertices, and it arises from a bounded number of pairs. By \cref{lem:trees} with all functions $f_z=1$, the expectation of the sum is at most $Cr$, and we can choose $C_F$ by Markov's inequality.
\item\label{ev:colors} \emph{If $\nu(H)<(1-\eps)r$, then $\Mst\xor M$ contains at least $\kappa r$ vertex-disjoint $M$-augmenting paths with at most $\ell$ edges, all of whose edges are bichromatic.} To prove it, note that $\abs M\le\nu(H)$, so $\abs{\Mst}-\abs M\ge\eps r$. By \cref{lem:augment} there are at least $\frac{\eps r}2$ vertex-disjoint augmenting paths with at most $\ell$ edges. They do not depend on the colors. A path with at most $\ell$ edges is properly colored with probability at least $2^{-\ell}$, and for disjoint paths these events are independent. So the expected number of properly colored paths is at least $\frac{\eps r}22^{-\ell}=2\kappa r$. The variance of a sum of independent indicators is at most its expectation. By Chebyshev's inequality, the number is less than half of its expectation with probability at most $\frac4{2\kappa r}$, which is at most $\omega$ if $r_0$ is large enough.
\end{enumerate}

\noindent For each round we need the following. Let $Z$ be the set that belongs to the trimming in this round, so $\Ko$ consists of the edges of $K$ that avoid $Z$.
\begin{enumerate}[label=(E\arabic*),resume]
\item\label{ev:Z} \emph{$\abs Z\le\zeta_0r$,} where $\zeta_0$ is a constant such that $2\zeta_0+\sqrt{C_F\zeta_0}\le\min\{\frac{g_0}8,\frac\rho{32}\}$. By \eqref{eq:Z} and Markov's inequality, this holds if $p_2$ is small enough and $d_2$ is large enough.
\item\label{ev:select} \emph{For each of the $\Nts$ tests, the guarantee of \cref{lem:sampling} holds,} with the accuracy $\gamma$ and the failure probability $\omega$.
\end{enumerate}

\subsection{The local view is almost correct}

The rule $b^\pi$ works with $\Ft$ and $\Kt$ instead of $F$ and $\Kx$. The next lemma shows that the difference is confined to a small set of vertices.

\begin{lemma}\label{lem:view}
Consider a round in which the events above hold, and let $W=Z\cup(F\xor\Ft)$. Then $\abs W\le\min\{\frac{g_0}8,\frac\rho{32}\}\,r$. Moreover, $\Kx$ and $\Kt$ contain the same edges that avoid $W$.
\end{lemma}
\begin{proof}
We start with the second part. If an edge of $\Kt$ avoids $W$, then it belongs to $\Ko\subseteq K$, it is bichromatic, and its endpoints are in $\Ft\setminus W\subseteq F$. So it belongs to $\Kx$. Conversely, an edge of $\Kx$ that avoids $W$ is an edge of $K$ that avoids $Z$, so it belongs to $\Ko$. It is bichromatic, and its endpoints are in $F\setminus W\subseteq\Ft$. So it belongs to $\Kt$.

Now we bound $\abs W$. Consider the graph $\Htil$ in step 1 of the rule, before the deletion of high degrees. It contains the edges of $H$ that avoid both $Z$ and $X_F$. These are exactly the edges of $H'$ that avoid $Z$. So the rule starts from the graph $H'$, damaged only at the vertices of $Z$, and then performs the same steps that define $\Ho$, $M$ and $F$.

Let $v$ be a vertex such that no vertex of $Z$ is within distance $R_F+1$ from $v$ in $H'$. We claim that $v\in F$ if and only if $v\in\Ft$. Every vertex within distance $R_F$ from $v$ in $H'$ has the same edges before and after the damage, since neither the vertex itself nor any of its neighbors is in $Z$. In particular its degree is the same, so the deletion of high degrees has the same effect on it. So the $R_F$-balls of $v$ in $\Ho$ and in the graph $\Htil$ that the rule uses are the same, and the claim follows.

Therefore every vertex of $F\xor\Ft$ is within distance $R_F+1$ in $H'$ from some $z\in Z$. Their number is at most $\sum_{z\in Z}\beta_z=\abs Z+\sum_{z\in Z}(\beta_z-1)$. By the Cauchy--Schwarz inequality and \ref{ev:balls}, the last sum is at most $\sqrt{\abs Z\cdot C_Fr}$. Altogether $\abs W\le2\abs Z+\sqrt{\abs Z\cdot C_Fr}$, and the lemma follows from \ref{ev:Z}.
\end{proof}

\subsection{Progress in one round}

We can now show that the potential $\Phi(\Kx)$ increases in every round, as long as $\Kx$ does not contain a sufficiently large matching. How large can we expect it to be? We compare it with a \emph{target matching} $Q$. For now, $Q$ can be any matching that satisfies the following conditions, where $V(Q)$ is the set of endpoints of its edges:
\begin{equation}\label{eq:target}
\text{all edges of $Q$ are bichromatic},\quad V(Q)\subseteq F,\quad\abs Q\le r,\quad Q\setminus K\subseteq\Mst .
\end{equation}

\begin{lemma}[Progress]\label{lem:progress}
Consider a round in which all good events hold. Let $K$ be the kept set at its beginning and $K^+$ the kept set at its end. Let $Q$ be a matching that satisfies \eqref{eq:target}. If $\nu(\Kx)<\abs Q-\rho r$, then $\Phi(\Kx^+)\ge\Phi(\Kx)+\frac{g_0}2r$.
\end{lemma}
\begin{proof}
Let $W$ be the set from \cref{lem:view}, and let $y^*$ be the vector of exact prices for $\Kt$. We proceed in three steps.

\smallskip\noindent\emph{Step 1: many edges of $Q$ have a large deficit, and have not arrived.}
By \cref{lem:phi}(b) and \cref{lem:view}, $\nu(\Kt)\le\nu(\Kx)+\abs W<\abs Q-\rho r+\abs W$. By \cref{lem:phi}(a),
\[
\sum_vy^*_v\le\Bigl(1+\frac\mu2\Bigr)\bigl(\abs Q-\rho r+\abs W\bigr).
\]
Let $Q'$ be the set of edges of $Q$ that avoid $W$. Then $\abs{Q'}\ge\abs Q-\abs W$. Since the edges of $Q'$ are disjoint, the sum of their deficits is at least
\[
\abs{Q'}-\sum_vy^*_v\ge\rho r-\frac\mu2\abs Q-3\abs W\ge\Bigl(1-\frac1{16}-\frac3{32}\Bigr)\rho r\ge\frac34\rho r .
\]
Here we used $\abs Q\le r$, $\mu=\frac\rho8$ and $\abs W\le\frac\rho{32}r$. The edges with deficit less than $\frac\rho4$ contribute at most $\frac\rho4r$ to this sum. So the edges with deficit at least $\frac\rho4=8\tau$ contribute at least $\frac\rho2r$, and since a deficit is at most $1$, there are at least $\frac\rho2r$ of them.

Let $e$ be one of these edges. By \cref{lem:phi}(c), the edges of $\Kt$ have deficit at most $(1+\mu)\tau<2\tau$. So $e\notin\Kt$. Since $e$ is bichromatic, has both endpoints in $F$, and avoids $W$, it follows from \cref{lem:view} that $e\notin K$. So $e\in\Mst$ by \eqref{eq:target}. By \ref{ev:training}, all but $\frac{\rho r}{32}$ of these edges have not arrived yet, and then they belong to $J$. We conclude that at least $\frac\rho2r-\frac\rho{32}r\ge\frac25\rho r$ edges of $Q'$ belong to $J$ and have deficit at least $8\tau$.

\smallskip\noindent\emph{Step 2: one of the tests finds many new edges.}
Let $uv$ be one of the edges that we just found, where $u$ has color L and $v$ has color R. Its endpoints are in $F$ and not in $W$, so they are in $\Ft$. Let $\pi_L$ and $\pi_R$ be the approximate prices $\yhat_u$ and $\yhat_v$, rounded up to multiples of $\tau$. By \cref{lem:local-prices},
\[
\pi_L+\pi_R\le(\yhat_u+\tau)+(\yhat_v+\tau)\le y^*_u+y^*_v+4\tau\le1-8\tau+4\tau=1-4\tau .
\]
So $\pi=(\pi_L,\pi_R)$ is a test, and $u,v\in F_\pi$. Hence each of the $\frac25\rho r$ edges belongs to $J[F_\pi]$ for some test $\pi$. They form a matching. So there is a test $\pi$ with $\nu(J[F_\pi])\ge\frac{2\rho}{5\Nts}r=\lambda_0r$.

Fix this test. We apply the sampling lemma. Note that $\nu(J)\le\nu(G)=r$, and that the algorithm can recognize the edges of $J$: it knows the colors, and when an edge arrives it finds out whether the edge belongs to $K$. By \ref{ev:select} the selected edges contain a matching $N\subseteq J[F_\pi]$ with
\[
\abs N\ge\frac{\lambda_0r}{33}-3\gamma r=\frac{\lambda_0r}{66}.
\]

\smallskip\noindent\emph{Step 3: the potential increases.}
Let $uv\in N$, where $u$ has color L. Since $u,v\in F_\pi$, we have $y^*_u\le\yhat_u+\tau\le\pi_L+\tau$ and $y^*_v\le\pi_R+\tau$. So the deficit of $uv$ is at least $1-\pi_L-\pi_R-2\tau\ge2\tau$. Moreover, $N$ is disjoint from $\Kt$, because $J$ is disjoint from $K$. All edges in $\Kt\cup N$ are bichromatic. So \cref{lem:gain} applies and gives
\[
\Phi(\Kt\cup N)\ge\Phi(\Kt)+\frac{\mu\tau^2}4\cdot\frac{\lambda_0r}{66}=\Phi(\Kt)+g_0r .
\]
It remains to go from $\Kt$ back to $\Kx$. Every edge of $\Kx$ that avoids $W$ is in $\Kt$. Every edge of $\Kt\cup N$ that avoids $W$ is in $\Kx^+$: for edges of $\Kt$ this is \cref{lem:view}, and an edge of $N$ is bichromatic, belongs to $K^+$, and its endpoints are in $\Ft\setminus W\subseteq F$. We use \cref{lem:phi}(b) twice and obtain
\[
\Phi(\Kx^+)-\Phi(\Kx)\ge\Phi(\Kt\cup N)-\Phi(\Kt)-2\Bigl(1+\frac\mu2\Bigr)\abs W\ge g_0r-\frac{g_0}2r ,
\]
since $2(1+\frac\mu2)\abs W\le4 \cdot \frac{g_0}8r$.
\end{proof}

\subsection{Progress in one phase}

It remains to choose the target matching $Q$. We take the bichromatic edges of $M$, and flip the properly colored augmenting paths from \ref{ev:colors}. See \cref{fig:phase}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,
  L/.style={circle,fill=cool,inner sep=2.5pt},
  R/.style={circle,draw=accent,fill=white,line width=1.1pt,inner sep=2.2pt}]
 \begin{scope}
 \node[L] (a0) at (0,0) {}; \node[R] (a1) at (1.15,0) {}; \node[L] (a2) at (2.3,0) {}; \node[R] (a3) at (3.45,0) {};
 \node[L] (a4) at (4.6,0) {}; \node[R] (a5) at (5.75,0) {};
 \draw[densely dashed,line width=1pt,ink] (a0)--(a1) (a2)--(a3) (a4)--(a5);
 \draw[line width=2pt,ink] (a1)--(a2) (a3)--(a4);
 \node[below=7pt,ink] at (2.87,0) {\small a properly colored augmenting path};
 \end{scope}
 \begin{scope}[shift={(7.6,0)}]
 \node[L] (b0) at (0,0) {}; \node[L] (b1) at (1.15,0) {}; \draw[line width=2pt,ink] (b0)--(b1);
 \node[R] (c0) at (2.1,0) {}; \node[R] (c1) at (3.25,0) {}; \draw[line width=2pt,ink] (c0)--(c1);
 \draw[ink!50,densely dotted,line width=0.8pt,rounded corners=5pt] (-0.35,-0.35) rectangle (3.6,0.35);
 \node[below=10pt,ink] at (1.62,0) {\small frozen edges, outside $F$};
 \end{scope}
\end{tikzpicture}
\caption{Edges of $M$ are drawn as thick lines, edges of $\Mst$ as dashed lines. Left: all edges of the path are bichromatic. So its inner vertices are matched by bichromatic edges of $M$, its ends are unmatched, and the whole path lives on $F$. The target matching $Q$ contains the dashed edges. Right: monochromatic edges of $M$ are frozen. They are disjoint from $F$, and can be added to any matching in $\Kx$.}
\label{fig:phase}
\end{figure}

\begin{lemma}\label{lem:phase}
Suppose that all good events hold. Let $H$ be the kept set at the beginning of a phase, and let $K$ be the kept set at its end. If $\nu(H)<(1-\eps)r$, then $\nu(K)\ge\nu(H)+\frac\kappa2r$.
\end{lemma}
\begin{proof}
Let $M_\times$ be the set of bichromatic edges of $M$. By \ref{ev:colors} there are at least $\kappa r$ disjoint $M$-augmenting paths in $\Mst\xor M$ whose edges are all bichromatic. The edges of $M$ on these paths belong to $M_\times$. Let $Q$ be the matching that we obtain from $M_\times$ by flipping these paths. Then
\[
\abs Q\ge\abs{M_\times}+\kappa r .
\]
We claim that $Q$ satisfies \eqref{eq:target} in every round of the phase. All its edges are bichromatic. A vertex is outside $F$ only if it is an endpoint of a monochromatic edge of $M$. The inner vertices of our paths are matched by bichromatic edges of $M$, the ends of the paths are not matched by $M$, and all other edges of $Q$ belong to $M_\times$. So all endpoints of $Q$ are in $F$. We have $\abs Q\le\nu(G)=r$. Finally, every edge of $Q$ belongs to $\Mst$ or to $M\subseteq H$, and $H$ is contained in the kept set during the entire phase. So $Q\setminus K\subseteq\Mst$.

We claim that at the end of the phase
\begin{equation}\label{eq:endphase}
\nu(\Kx)\ge\abs Q-\rho r .
\end{equation}
Suppose not. Since $\Kx$ only grows, $\nu(\Kx)<\abs Q-\rho r$ holds at the beginning of each of the $\Nrd$ rounds. By \cref{lem:progress}, the potential increases by at least $\frac{g_0}2r$ in each round. At the end it is at least $\Nrd\cdot\frac{g_0}2r>2r$. This is impossible, since $\Phi(\Kx)\le(1+\frac\mu2)\nu(\Kx)<2r$ by \cref{lem:phi}(a).

Take a maximum matching in $\Kx$, and add to it the monochromatic edges of $M$. These belong to $H\subseteq K$, and they are disjoint from $F$. So the result is a matching in $K$, and by \eqref{eq:endphase}
\[
\nu(K)\ge\abs Q-\rho r+\abs{M\setminus M_\times}\ge\abs M+(\kappa-\rho)r .
\]
By \ref{ev:ZF} and \ref{ev:M}, $\abs M\ge\nu(\Ho)-\rho r\ge\nu(H)-\frac\kappa8r-\rho r$. Since $\rho\le\frac\kappa8$,
\[
\nu(K)\ge\nu(H)+\Bigl(\kappa-\frac\kappa8-2\rho\Bigr)r\ge\nu(H)+\frac\kappa2r .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:known}]
With probability at least $1-\delta$ all good events hold. Suppose that $\nu(K)<(1-\eps)r$ at the end. Since $K$ only grows, $\nu(H)<(1-\eps)r$ at the beginning of each of the $\Nph$ phases. By \cref{lem:phase}, $\nu(K)\ge\Nph\cdot\frac\kappa2r\ge r$ at the end, which is a contradiction.

At the beginning $K=\emptyset$. In each round, the bound $\abs K\le Ar$ is replaced by $\abs K\le(A+\Nts A')r$, where $A'$ is the constant from \cref{lem:sampling}. There is a constant number of rounds, so at the end $\abs K\le\bar Ar$ for a constant $\bar A$. Note that there is no circularity in the choice of the constants. The constants of \cref{sec:constants} depend only on $\eps$ and $\delta$. The constants of a round depend on them and on the bound $A$ from the previous round.

After the training, the algorithm reads the rest of the stream and stores the edges that are selected by its rules. Every edge of $K$ arrives at some point, either during the training or later, and is stored when it arrives. So at the end of the stream all of $K$ is stored.
\end{proof}

\section{Unknown Length, and the Space Bound}\label{sec:unknown}

In this section we prove \cref{thm:main}. First we remove the assumption that the length of the stream is known. Then we count bits.

\subsection{Late windows}

Let $r_0$ and $\bar A$ be the constants of \cref{thm:known} for the parameters $\frac\eps2$ and $\frac\delta2$. Let
\[
\eta=\frac{\eps\delta}{16} .
\]
We consider the guesses $m_0=1$ and $m_{i+1}=\ceil{(1+\eta)m_i}$, as long as $m_i\le n^2$. They are strictly increasing. The \emph{window} of the guess $m_i$ consists of the positions
\[
o_i+1,\;o_i+2,\;\dots,\;m_i,\qquad\text{where }o_i=\floor{\eta m_i}
\]
in the stream. Its length $m_i-o_i\ge(1-\eta)m_i$ is known in advance.

\begin{algobox}{The algorithm for \cref{thm:main}}
Run the following in parallel.
\begin{itemize}
\item \emph{Buffer.} Store all edges, as long as there are at most $4r_0n$ of them.
\item \emph{Copies.} For each guess $m_i$, run a fresh copy of the algorithm of \cref{thm:known}, with parameters $\frac\eps2$ and $\frac\delta2$, on the edges in the window of $m_i$. The copy is created when its window begins. If it wants to store more than $\bar An$ edges, it is discarded. When its window ends, compute a maximum matching of the edges that it stores (or the empty matching if it was discarded), write this matching over the \emph{saved matching}, and erase the copy.
\end{itemize}
At the end of the stream, if the stream had at most $4r_0n$ edges, output a maximum matching of the buffer. Otherwise output the saved matching.
\end{algobox}

The output is always a matching of $G$, since all stored edges are edges of $G$. This is property (ii) of \cref{thm:main}.

\begin{lemma}\label{lem:live}
At every position of the stream, at most $1+\frac{\ln(2/\eta)}{\ln(1+\eta)}$ copies are active.
\end{lemma}
\begin{proof}
If the copy of $m_i$ is active at position $t$, then $o_i<t\le m_i$. Since $o_i>\eta m_i-1$, this implies $t\le m_i<\frac{t+1}\eta\le\frac{2t}\eta$. So any two guesses whose copies are active differ by a factor of less than $\frac2\eta$. Since $m_{i+1}\ge(1+\eta)m_i$, the bound follows.
\end{proof}

\begin{lemma}\label{lem:correct}
With probability at least $1-\delta$, the output has at least $(1-\eps)\nu(G)$ edges.
\end{lemma}
\begin{proof}
If $m\le4r_0n$, then the output is a maximum matching. So let $m>4r_0n$, and let $m_i$ be the largest guess with $m_i\le m$. Since $m<n^2$ and the next guess is larger than $m$, we have $\ceil{(1+\eta)m_i}>m$, and hence $m<(1+\eta)m_i$. The copy of $m_i$ has finished by the end of the stream, and no copy has finished after it. So the output is the matching of this copy. Note that $i$ depends only on $m$, and not on the order of the stream or on the coins.

Let $G_i$ be the graph that consists of the edges in the window of $m_i$. We claim that it contains almost all of a maximum matching. The number of positions outside the window is
\[
m-(m_i-o_i)\le m-(1-\eta)m_i\le m-\frac{1-\eta}{1+\eta}m\le2\eta m .
\]
Fix a maximum matching $\Mst$ of $G$. Since the order is random, each of its edges is outside the window with probability at most $2\eta$. By Markov's inequality, with probability at least $1-\frac{8\eta}\eps=1-\frac\delta2$, at most $\frac\eps4\nu(G)$ of them are outside the window, and then $\nu(G_i)\ge(1-\frac\eps4)\nu(G)$.

Now condition on the set of edges of $G_i$. Their order within the window is uniformly random, and the coins of the copy are independent of the order. By \cref{fact:cover},
\[
\nu(G_i)\ge\frac{\abs{G_i}}{2n}\ge\frac{(1-\eta)m}{2(1+\eta)n}\ge\frac m{4n}>r_0 .
\]
So \cref{thm:known} applies. With probability at least $1-\frac\delta2$, the final kept set of the copy has at most $\bar A\nu(G_i)\le\bar An$ edges, and contains a matching with at least $(1-\frac\eps2)\nu(G_i)$ edges. In this case the copy is not discarded, because at every time its stored edges are part of the final kept set.

Altogether, with probability at least $1-\delta$, the output has at least $(1-\frac\eps2)(1-\frac\eps4)\nu(G)\ge(1-\eps)\nu(G)$ edges.
\end{proof}

\subsection{Counting bits}

\begin{lemma}\label{lem:space}
For every arrival order and every outcome of the coins, each copy uses at most $C\,n\log n$ bits.
\end{lemma}
\begin{proof}
A copy stores at most $\bar An$ edges. Each of them takes $2\ceil{\log n}$ bits, and $O(1)$ additional bits that say which rules selected it and to which of the current samples it belongs. There is a constant number of phases, rounds and tests. So it is enough to bound the space that is used for a single round and a single test.

What has to be remembered for a round is small. For each vertex we store its random bits, its color, and its membership in the sets $X_F$ and $X$. This takes $O(1)$ bits. The rule that is produced by \Select{} is described by the last stage in which the vertex was active. This is a number between $0$ and $s=O(\log n)$, so it takes $O(\log\log n)$ bits.

While \Select{} is running, we need four registers per vertex: the estimate $\hhat_i(w)$, the register $\ghat_i(v)$, the number of sampled edges, and the accumulated load $\sum_{j\le i}a_j\ghat_j(v)$. The number of sampled edges is at most $n$. We claim that the other three registers can be stored exactly with $O(\log n)$ bits.
\begin{itemize}
\item The coefficients $\beta_w(Y)$ take constantly many rational values. Let $c_0$ be a common denominator. The number $q_i^{-1}$ is a power of two with $q_i^{-1}\le2D_0^\varphi\le Cn$. So $c_0\hhat_i(w)$ is an integer. The sum that defines it has at most $n^{2k}+1$ terms, each of them at most $C(Cn)^k$ in absolute value. Hence $c_0\hhat_i(w)$ has $O(k\log n)=O(\log n)$ bits. Similarly, $c_0\ghat_i(v)$ is a sum of at most $n$ integers of this size, multiplied by $q_i^{-1}$.
\item For the load, recall that $\theta=\frac1t$ for an integer $t$. The weights are
\[
a_j=\frac{\theta A_0}{D_j}=\frac\theta{2n}(1+\theta)^j=\frac{(t+1)^j}{2n\,t^{j+1}} .
\]
So all of them have the common denominator $2nt^s$, for $j<s$. Since $s=O(\log n)$ and $t$ is a constant, $2nt^s$ has only $O(\log n)$ bits. Consequently $2c_0nt^s\cdot\sum_{j\le i}a_j\ghat_j(v)$ is an integer with $O(\log n)$ bits.
\end{itemize}

The algorithm also needs some working space that is not multiplied by $n$. The sets in $\Yk(w;K'_i)$ are enumerated with a constant number of pointers to stored edges. The number $D_i=2A_0n\bigl(\frac t{t+1}\bigr)^i$ is a rational number with $O(\log n)$ bits. Since $\frac1\varphi$ is an integer, we find $q_i=2^{-a}$ by taking the smallest integer $a\ge0$ with $2^{a/\varphi}\ge D_i$. By the computation after \eqref{eq:asum}, if $i$ is the last stage in which both endpoints of an edge $e$ were active, then
\[
x_e=\sum_{j\le i}a_j=\frac{A_0}{D_{i+1}}-\frac{A_0}{D_0}=\frac1{2n}\Bigl((1+\theta)^{i+1}-1\Bigr) .
\]
So $x_e$ can be computed when the edge arrives, in $O(\log n)$ bits. Since $p_e$ is a multiple of $2^{-\ceil{2\log n}}$, the coin for $e$ needs $O(\log n)$ fair coins. Sampling from binomial distributions, and counting positions in the stream, takes $O(\log n)$ bits.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Property (ii) is clear, and property (iii) is \cref{lem:correct}. For property (i), we add up the space.
\begin{itemize}
\item The buffer has at most $4r_0n$ edges, and takes $O(n\log n)$ bits.
\item By \cref{lem:live} there is a constant number of active copies, and by \cref{lem:space} each of them takes $O(n\log n)$ bits.
\item The saved matching has at most $n/2$ edges, and takes $O(n\log n)$ bits.
\item The guesses are generated one after the other, and only those of active copies have to be stored, together with the position in the stream. This takes $O(\log n)$ bits.
\item When a copy finishes, we have to compute a maximum matching in a graph with $O(n)$ edges. Edmonds' algorithm~\cite{Edm65} does this in $O(n\log n)$ bits. We compute one such matching at a time.
\end{itemize}
The implied constants depend only on $\eps$ and $\delta$, and they are computable by \cref{rem:computable}.
\end{proof}

\begin{remark}
For fixed $\eps$ and $\delta$ the running time of the algorithm is polynomial in $n$. The slowest step is the enumeration of the sets in $\Yk(w;K'_i)$, which takes time $n^{O(k)}$. It can be improved, but we did not try to do so.
\end{remark}

\section{The Lower Bound}\label{sec:lower}

The lower bound follows from a counting argument. A perfect matching on $n$ vertices contains $\Theta(n\log n)$ bits of information, and an algorithm that outputs half of its edges has to remember a constant fraction of this information.

\begin{proof}[Proof of \cref{thm:lower}]
For an even number $a\ge2$ let $P(a)=(a-1)(a-3)\cdots3\cdot1$ be the number of perfect matchings on $a$ vertices, and let $P(0)=1$. We run the algorithm on a uniformly random perfect matching $G$ on $[n]$. To generate the random order, we sort the $n/2$ edges of $G$ lexicographically and then apply a random permutation $\pi$ of the positions, which is independent of $G$.

For every $G$ the algorithm succeeds with probability at least $\frac23$, over the choice of $\pi$ and of the coins. So there are a fixed permutation $\pi$ and a fixed outcome of the coins for which it succeeds on at least $\frac23P(n)$ of the graphs. Fix both of them. Now the output depends only on the content of the memory at the end of the stream. If the algorithm uses at most $s$ bits, then there are fewer than $2^{s+1}$ possible contents, and hence fewer than $2^{s+1}$ possible outputs.

How many graphs can share the same output? If the algorithm succeeds on $G$, its output is a set of at least $(1-\eps)\frac n2\ge\frac n4$ edges of $G$. Put $j=\ceil{n/4}$. A given matching with at least $j$ edges is contained in at most $P(n-2j)$ perfect matchings, since the remaining edges form a perfect matching on the remaining vertices. Therefore
\[
\tfrac23P(n)\le2^{s+1}\,P(n-2j).
\]
The quotient $P(n)/P(n-2j)$ is the product of the $j$ odd numbers $n-1,n-3,\dots,n-2j+1$. Since $n$ is even, $2j\le\frac n2+1$, so each of them is at least $\frac n2$. We get
\[
s\ge j\log\frac n2+\log\frac23-1\ge\frac n4\log\frac n2-2 .\qedhere
\]
\end{proof}

\section{Discussion}\label{sec:discussion}

The algorithm has to make decisions about vertices without seeing the edges that these decisions depend on. It manages to do so because it never needs a decision for an individual vertex. It only needs sums over many neighbors, and sums can be estimated from very sparse samples. This principle is due to~\cite{FHMa26}. What we add is a different way of accounting for the failures. Once we give up the wish that no vertex fails, and ask only that the failures are small in expectation relative to $\nu(G)$, all logarithms disappear from the analysis. The expected damage is a sum of a polynomial against an exponential, and it does not know about $n$. The remaining logarithm is the one that is needed to write down the name of a vertex.

The two parts of the improvement are independent of each other. The late windows use nothing about the algorithm that runs inside them, except that it works on every graph with a large enough matching when the length of the stream is known. So they can be combined with other algorithms for random-order streams that output a matching, and they remove the logarithmic factor for guessing the length. In particular, one may ask what they give together with the analysis of~\cite{FHMa26}. There, one also has to treat graphs whose maximum matching is polylogarithmically small without storing them in full. For this regime there are exact kernels with $O(k^2)$ edges for graphs with $\nu(G)\le k$, in the spirit of~\cite{CCEHMMV16}. We expect that such a combination also leads to a bound of $O_\eps(n\log n)$ bits for unweighted graphs, and it may be a good starting point for some of the questions below. We chose the first-moment route because it leads to a threshold that does not depend on $n$ at all, and because it gives a complete proof from first principles.

We conclude with some open questions.

\begin{enumerate}[label=\arabic*.]
\item \emph{The dependence on $\eps$.} Our function $g$ is enormous. In every round, the new bound on $\abs K$ is a fixed number of exponentials applied to the previous one, and the number of rounds is itself exponential in $1/\eps$. So, for constant $\delta$, the function $g$ is bounded by a tower of exponentials whose height is $2^{O(1/\eps)}$. The lower bound in~\cite{AB21} excludes $\exp((1/\eps)^{0.99})$. The truth is probably closer to the lower bound. It would already be interesting to replace the tower by a fixed number of exponentials.
\item \emph{High probability.} Our success probability is an arbitrary constant. In~\cite{FHMa26} it is $1-\delta$ for every $\delta$, where the space depends polylogarithmically on $1/\delta$. Is there an algorithm that succeeds with probability $1-1/n$ and uses $O_\eps(n\log n)$ bits? Independent repetitions do not help directly, since all of them have to read the same random order.
\item \emph{Weights.} The algorithm of~\cite{FHMa26} also handles weighted graphs. Can the exponent of the logarithm be made independent of $\eps$ in this case, and can it be made $1$ when the weights have $O(\log n)$ bits?
\item \emph{Estimating the size.} The lower bound of \cref{thm:lower} uses that the matching has to be written down. Suppose that we only want to know $\nu(G)$ up to a factor of $1-\eps$. For a constant-factor approximation, $O(\log^2n)$ bits are enough in random order~\cite{FHMo26}. What is the right bound for accuracy $1-\eps$?
\item \emph{Determinism.} The $(\frac23-\eps)$-approximation of Bernstein~\cite{Ber20} is a deterministic algorithm, and the only randomness is in the order of the stream. Our algorithm tosses many coins. Are they necessary?
\end{enumerate}

Finally, the idea of estimating sums of local functions of a graph that is only promised, and not yet seen, does not seem to be specific to matchings. It would be interesting to find other problems in random-order streams to which it applies.

\bibliographystyle{alpha}
\bibliography{refs}

@article{Edm65,
  author  = {Jack Edmonds},
  title   = {Paths, trees, and flowers},
  journal = {Canadian Journal of Mathematics},
  volume  = {17},
  pages   = {449--467},
  year    = {1965}
}

@article{Kon31,
  author  = {D{\'e}nes K{\H{o}}nig},
  title   = {Gr{\'a}fok {\'e}s m{\'a}trixok},
  journal = {Matematikai {\'e}s Fizikai Lapok},
  volume  = {38},
  pages   = {116--119},
  year    = {1931}
}

@article{HK73,
  author  = {John E. Hopcroft and Richard M. Karp},
  title   = {An $n^{5/2}$ algorithm for maximum matchings in bipartite graphs},
  journal = {SIAM Journal on Computing},
  volume  = {2},
  number  = {4},
  pages   = {225--231},
  year    = {1973}
}

@article{FKMSZ05,
  author  = {Joan Feigenbaum and Sampath Kannan and Andrew McGregor and Siddharth Suri and Jian Zhang},
  title   = {On graph problems in a semi-streaming model},
  journal = {Theoretical Computer Science},
  volume  = {348},
  number  = {2--3},
  pages   = {207--216},
  year    = {2005}
}

@inproceedings{GKK12,
  author    = {Ashish Goel and Michael Kapralov and Sanjeev Khanna},
  title     = {On the communication and streaming complexity of maximum bipartite matching},
  booktitle = {Proceedings of the 23rd Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {468--485},
  year      = {2012}
}

@inproceedings{Kap21,
  author    = {Michael Kapralov},
  title     = {Space lower bounds for approximating maximum matching in the edge arrival model},
  booktitle = {Proceedings of the 32nd Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {1874--1893},
  year      = {2021}
}

@inproceedings{AJX26a,
  author    = {Sepehr Assadi and Max Jiang and Mars Xiang},
  title     = {Semi-streaming matching in a single pass: A new framework for lower bounds via blueprints},
  booktitle = {Proceedings of the 58th Annual {ACM} Symposium on Theory of Computing ({STOC})},
  pages     = {979--990},
  year      = {2026},
  note      = {Full version: arXiv:2607.14644}
}

@misc{AJX26b,
  author = {Sepehr Assadi and Max Jiang and Mars Xiang},
  title  = {Semi-streaming matching in a single pass {II}: Greedy is optimal},
  year   = {2026},
  note   = {arXiv:2607.14656}
}

@inproceedings{KMM12,
  author    = {Christian Konrad and Fr{\'e}d{\'e}ric Magniez and Claire Mathieu},
  title     = {Maximum matching in semi-streaming with few passes},
  booktitle = {Approximation, Randomization, and Combinatorial Optimization ({APPROX}/{RANDOM})},
  pages     = {231--242},
  year      = {2012}
}

@inproceedings{Kon18,
  author    = {Christian Konrad},
  title     = {A simple augmentation method for matchings with applications to streaming algorithms},
  booktitle = {43rd International Symposium on Mathematical Foundations of Computer Science ({MFCS})},
  series    = {LIPIcs},
  volume    = {117},
  pages     = {74:1--74:16},
  year      = {2018}
}

@inproceedings{GKMS19,
  author    = {Buddhima Gamlath and Sagar Kale and Slobodan Mitrovi{\'c} and Ola Svensson},
  title     = {Weighted matchings via unweighted augmentations},
  booktitle = {Proceedings of the 2019 {ACM} Symposium on Principles of Distributed Computing ({PODC})},
  pages     = {491--500},
  year      = {2019}
}

@inproceedings{ABBMS19,
  author    = {Sepehr Assadi and MohammadHossein Bateni and Aaron Bernstein and Vahab Mirrokni and Cliff Stein},
  title     = {Coresets meet {EDCS}: Algorithms for matching and vertex cover on massive graphs},
  booktitle = {Proceedings of the 30th Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {1616--1635},
  year      = {2019}
}

@inproceedings{FHMRR20,
  author    = {Alireza Farhadi and MohammadTaghi Hajiaghayi and Tung Mai and Anup Rao and Ryan A. Rossi},
  title     = {Approximate maximum matching in random streams},
  booktitle = {Proceedings of the 31st Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {1773--1785},
  year      = {2020}
}

@inproceedings{Ber20,
  author    = {Aaron Bernstein},
  title     = {Improved bounds for matching in random-order streams},
  booktitle = {47th International Colloquium on Automata, Languages, and Programming ({ICALP})},
  series    = {LIPIcs},
  volume    = {168},
  pages     = {12:1--12:13},
  year      = {2020}
}

@inproceedings{AB21,
  author    = {Sepehr Assadi and Soheil Behnezhad},
  title     = {Beating two-thirds for random-order streaming matching},
  booktitle = {48th International Colloquium on Automata, Languages, and Programming ({ICALP})},
  series    = {LIPIcs},
  volume    = {198},
  pages     = {19:1--19:13},
  year      = {2021},
  note      = {Full version: arXiv:2102.07011}
}

@inproceedings{HW24,
  author    = {Diba Hashemi and Weronika Wrzos-Kaminska},
  title     = {Weighted matching in the random-order streaming and robust communication models},
  booktitle = {Approximation, Randomization, and Combinatorial Optimization ({APPROX}/{RANDOM})},
  year      = {2024},
  note      = {arXiv:2408.15434}
}

@misc{FHMa26,
  author = {Alireza Farhadi and Mohammadtaghi Hajiaghayi and Mohammad Mahdavi},
  title  = {Maximum-weight matching in random-order streams: A one-pass $(1-\epsilon)$-approximation},
  year   = {2026},
  note   = {arXiv:2611.17248v2, December 2026}
}

@misc{FHMo26,
  author = {Alireza Farhadi and Mohammadtaghi Hajiaghayi and Morteza Monemizadeh},
  title  = {Constant-factor matching-size estimation in random-order streams},
  year   = {2026},
  note   = {arXiv:2611.21294}
}

@inproceedings{NO08,
  author    = {Huy N. Nguyen and Krzysztof Onak},
  title     = {Constant-time approximation algorithms via local improvements},
  booktitle = {49th Annual {IEEE} Symposium on Foundations of Computer Science ({FOCS})},
  pages     = {327--336},
  year      = {2008}
}

@article{NS94,
  author  = {Noam Nisan and Mario Szegedy},
  title   = {On the degree of {B}oolean functions as real polynomials},
  journal = {Computational Complexity},
  volume  = {4},
  pages   = {301--313},
  year    = {1994}
}

@incollection{McD89,
  author    = {Colin McDiarmid},
  title     = {On the method of bounded differences},
  booktitle = {Surveys in Combinatorics, 1989},
  series    = {London Mathematical Society Lecture Note Series},
  volume    = {141},
  pages     = {148--188},
  publisher = {Cambridge University Press},
  year      = {1989}
}

@book{DP09,
  author    = {Devdatt P. Dubhashi and Alessandro Panconesi},
  title     = {Concentration of Measure for the Analysis of Randomized Algorithms},
  publisher = {Cambridge University Press},
  year      = {2009}
}

@inproceedings{CCEHMMV16,
  author    = {Rajesh Chitnis and Graham Cormode and Hossein Esfandiari and MohammadTaghi Hajiaghayi and Andrew McGregor and Morteza Monemizadeh and Sofya Vorotnikova},
  title     = {Kernelization via sampling with applications to finding matchings and related problems in dynamic graph streams},
  booktitle = {Proceedings of the 27th Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  pages     = {1326--1344},
  year      = {2016}
}

\end{document}